\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapmathsize}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}}
  \mapmathsize{big}\mapmathsize{Big}\mapmathsize{bigg}\mapmathsize{Bigg}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{hatwide}{0302}
  \pdfglyphtounicode{tildewide}{0303}
\fi
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{graphicx,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{linkblue}{RGB}{19,74,119}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
            pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={A sharp decay dichotomy for the Korteweg–de Vries equation at critical lengths},
pdfauthor={Haibo Lu},pdfsubject={Nonlinear asymptotic stability, boundary dissipation and resonance}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cN}{\mathcal N}
\newcommand{\cX}{\mathcal X}
\newcommand{\cK}{\mathcal K}
\newcommand{\cD}{\mathcal D}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ol}{\overline}
\newcommand{\tr}{\mathcal T}
\newcommand{\Obs}{\mathcal O}
\newcommand{\fast}{\mathcal W_{\mathrm f}}
\newcommand{\Bilin}{\mathcal B}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\begin{document}
\title[Sharp decay of KdV at critical lengths]{A sharp decay dichotomy for the Korteweg--de Vries equation at critical lengths}
\author{Haibo Lu}
\address{Shanghai Institute of Technology, Shanghai, China}
\date{}
\subjclass[2020]{Primary 35Q53, 35B40. Secondary 35B35, 93D20, 11G30}
\keywords{Korteweg--de Vries equation, critical length, nonlinear stability, boundary dissipation, sharp decay}
\begin{abstract}
We consider the real Korteweg--de Vries equation with homogeneous
Dirichlet and zero right Neumann conditions. Assuming OpenAI's
external complex Schanuel theorem, we prove a sharp small-data
dichotomy at every critical length. Exponentially decaying data
form a local analytic graph in $L^2$. Every other small solution has
norm comparable to $t^{-1/2}$. Comparing boundary traces over two
periods gives $\|u_0\|_2^2-\|u(2T)\|_2^2\ge c\|u_0\|_2^4$ for a
common period $T$ of the undamped linear modes and $c>0$.
At a fixed critical length it suffices that each undamped oscillatory
mode produce a nonzero quadratic boundary trace at twice its frequency.
This test is vacuous for a lone stationary mode. We verify it
independently for twelve lengths and infinite families in
every undamped dimension. A cubic flow determines the optimal uniform
coefficient. At $14\pi$ a stationary direction coexists with one
oscillatory plane. We classify the three positive limits of
$\sqrt t\,\|u(t)\|_2$ and realize each with arbitrarily small data.
\end{abstract}
\maketitle
\section{Introduction}
We consider the unforced real Korteweg--de Vries equation
\begin{equation}\label{eq:kdv}
 \begin{cases}
 u_t+u_x+u_{xxx}+u u_x=0,&t>0,\quad 0<x<L,\\
 u(t,0)=u(t,L)=u_x(t,L)=0,& t>0,\\
 u(0,x)=u_0(x),&0<x<L.
 \end{cases}
\end{equation}
The squared $L^2$ norm decreases at the rate $|u_x(t,0)|^2$.
For the linearized equation this observation vanishes on a nonzero
space of periodic solutions precisely at the critical lengths
identified by Rosier \cite[Lemma~3.5]{Rosier},
\begin{equation}\label{eq:lengths}
 \cN=\left\{2\pi\sqrt{N/3}: N=k^2+kl+l^2,\quad
                      k,l\text{ positive integers}\right\}.
\end{equation}
Let $M$ be the real space of undamped initial states. Its
dimension counts the ordered pairs in \eqref{eq:lengths} for this
$N$. A diagonal pair gives a stationary direction, an off-diagonal
pair and its reverse an oscillatory plane.

Does nonlinear interaction dissipate all sufficiently small states
at these lengths, and how fast can a fixed solution decay?
Niu and Xiang \cite[\S2.4.5]{NX} singled out the problem of
polynomial decay for odd $\dim M>1$ and the distinction between
$3\nmid N$ and $3\mid N$ in even dimension. We obtain the same sharp norm
exponent in all three cases. The key condition concerns a linear boundary
problem at twice each positive frequency. For the statement at
\emph{all} critical lengths we use the complex Schanuel theorem of
OpenAI \cite[Theorem~1.1, December 11 release]{Schanuel}. We also
give results independent of that input.

\subsection{The decay dichotomy}
Write $H=L^2(0,L;\R)$, with norm $\|\cdot\|$, and let $P,Q$ be
the orthogonal projections onto $M,M^\perp$. We use the global
energy solution in $C([0,\infty);H)\cap
L^2_{\mathrm{loc}}([0,\infty);H^1_0(0,L))$ constructed in
Proposition~\ref{prop:wp}. The boundary derivative at zero is a
trace in $L^2$ of time.

Each pair $k>l$ gives a positive undamped frequency
$p=(2k+l)(k-l)(k+2l)/(3N)^{3/2}$. To test the boundary response at
$2p$, set $\Gamma_{2p}=h'(0)$, where $h$ solves
$h'''+h'-2\ii p h=0$ with $h(0)=-1$,
$h(L)=-\exp(4\pi\ii(k-l)/3)$ and $h'(L)=0$.
Lemma~\ref{lem:modes} and Proposition~\ref{prop:cubics}
give unique solvability.

\begin{theorem}\label{thm:main}
Assume the external complex Schanuel theorem stated in
Section~\ref{sec:input}. For every $L\in\cN$ there are $\varepsilon,c_0,C,\omega>0$
and a real analytic map $\gamma$ from a neighbourhood of zero
in $M^\perp$ into $M$ satisfying $\gamma(0)=D\gamma(0)=0$.
For $\|u_0\|\le\varepsilon$ put
$r_0=\|Pu_0-\gamma(Qu_0)\|$. Then for all $t\ge0$,
\begin{align}
 \|u(t)\|&\le \frac{C\|u_0\|}{\sqrt{1+t\|u_0\|^2}},
      \label{eq:uniform}\\
 \frac{c_0 r_0}{\sqrt{1+t r_0^2}}\ &\le\ \|u(t)\|\ \le\
 C\left(\frac{r_0}{\sqrt{1+t r_0^2}}+\ee^{-\omega t}\|u_0\|\right).
      \label{eq:two-sided}
\end{align}
The graph of $\gamma$ is locally invariant. It consists precisely
of the small initial states with exponential decay.
At a given critical length the same conclusions follow without
this external theorem under the sufficient condition
\begin{equation}\label{eq:test}
 \Gamma_{2p}\ne0 \qquad\text{for every positive undamped frequency }p.
\end{equation}
\end{theorem}

We call solutions on this graph fast and the other small solutions
slow. Every slow solution has $\|u(t)\|\asymp t^{-1/2}$ and
$\|u(t)\|^2\asymp t^{-1}$ as $t\to\infty$.
The graph has codimension $\dim M$. Since $\gamma(0)=0$,
every sufficiently small nonzero datum in $M$ is slow.

Outside $\cN$ the whole sufficiently small ball decays exponentially.
Indeed the linear solution operator satisfies $\|S(t_0)\|<1$
for some $t_0>0$ by Section~\ref{sec:modes}.
By the proof of Proposition~\ref{prop:wp}, $S(t_0)$ is the derivative
at zero of the nonlinear time-$t_0$ map.
The smallness restriction is essential.
Doronin and Natali \cite[Theorem~1 and \S3]{DN} constructed
nonzero stationary solutions, with repetition of a shorter period
giving examples on every interval. All constants here may depend
on the fixed length.

In the notation of \cite[Definition~2.4]{NX}, $\cN^1$ consists of
lengths with only a diagonal pair. Since $N\equiv(k-l)^2\pmod3$,
the lengths in $\cN^2$ have $N\equiv1\pmod3$ and even $\dim M$.
Those in $\cN^3$ have $3\mid N$ and at least one off-diagonal pair.
They have even $\dim M$ in the absence of a diagonal pair.
If a diagonal pair is also present, we call the length \emph{mixed}.
Then $\dim M$ is odd and greater than one.

\begin{corollary}\label{cor:independent}
\textup{(1)} If the only pair is diagonal, \eqref{eq:test} is vacuous.

\noindent\textup{(2)} Direct verification gives \eqref{eq:test}
for each of the twelve values
\[
 N=7,\ 21,\ 91,\ 93,\ 147,\ 273,\ 7203,\ 11419,\ 27979,\
 40719,\ 447811,\ 714717675 .
\]
\noindent\textup{(3)} For every integer $m\ge1$ there exist three
infinite sequences of distinct critical lengths. Two have $\dim M=2m$,
one in $\cN^2$ and one in $\cN^3$. The third consists of mixed lengths
in $\cN^3$ with $\dim M=2m+1$. Every member satisfies \eqref{eq:test}
without the complex Schanuel theorem. The set of undamped frequencies
is constant within each sequence separately.

In all three parts Theorem~\ref{thm:main} thus applies independently
of the external theorem.
\end{corollary}
\begin{proof}
\textup{(1)} There are no positive frequencies to test.

\noindent\textup{(2)} Section~\ref{sec:finite} verifies all 33 tests
at the twelve lengths by interval arithmetic.

\noindent\textup{(3)} Appendix~\ref{sec:bases} constructs a base for
each sequence and verifies \eqref{eq:test} along prime multiples of it.
\end{proof}

\subsection{Uniform and individual leading coefficients}
Under \eqref{eq:test}, for each sufficiently small fixed $r>0$ we prove that
\begin{equation}\label{eq:preview}
 \lim_{t\to\infty}\sqrt t\sup_{\|u_0\|\le r}\|u(t)\|
       =C_L\in(0,\infty).
\end{equation}
In fact the sets of states $\sqrt t\,u(t)$ obtained from the
ball converge in Hausdorff distance, with an error $O(t^{-\kappa})$
for some $\kappa>0$. By Theorem~\ref{thm:envelope} and
Lemma~\ref{lem:image} their limit
is the closure of the image of $M$ at time one under a homogeneous
cubic equation. Its coefficients require only linear boundary
problems. Formula~\eqref{eq:Jmax} gives a maximization on the
unit sphere for $C_L$, and \eqref{eq:finite-R} controls the error
of restricting the initial amplitudes to a ball.

The datum in \eqref{eq:preview} may vary with $t$.
For fixed data, Theorem~\ref{thm:small-dim} gives all
limits of $\sqrt t\|u(t)\|$ when $\dim M\le3$. At the first mixed
length $14\pi$ the limit is zero on the fast graph. The positive
limits are $3$ (stationary), $259.68466\ldots$ (mixed) and
$285.67899\ldots$ (oscillatory). The last equals $C_{14\pi}$ by
Section~\ref{sec:three}. Section~\ref{sec:finite} gives the numerical
enclosures. In higher dimensions we determine the
limiting scaled stationary energy when present and realize
selected limits without classifying all individual motions.

\subsection{Relation to prior work}
Chu, Coron and Shang \cite[(1.3), Theorem~1.1 and Remark~4.1]{CCS}
proved local asymptotic stability when the only pair is diagonal,
with $\|u(t)\|\le\kappa/\sqrt t$ for any $\kappa>3$ on a
sufficiently small ball depending on $\kappa$.
Tang, Chu, Shang and Coron \cite[Theorem~1.1 and Remark~3.2]{TCSC}
treated the two-dimensional center at $2\pi\sqrt{7/3}$.
They obtained matching upper and lower bounds of order
$\|u_0\|/\sqrt{1+t\|u_0\|^2}$ on an exponentially attracting
center manifold.

Nguyen \cite[Theorem~1.1, (1.14)--(1.17)]{Nguyen} established
the $O(t^{-1/2})$ norm bound if $\dim M=1$ or if $p_ms_m\ne0$
for every pair indexed by $k\ge l$. In \cite[(1.11)--(1.13)]{Nguyen},
$p_m$ is the frequency $p$ of \eqref{eq:waves} for that pair and $s_m$
is a second-harmonic expression compared with our boundary response
in Section~\ref{sec:input}. The second alternative excludes all
diagonal pairs.
The lower bound in \cite[Proposition~1.1]{Nguyen} has different
quantifiers. For some $c(L)>0$ and each $\epsilon>0$ there exist a
datum of norm at most $\epsilon$ and a time $t>0$ with
$\|u(t)\|\ge c(L)\log(t+2)/t$. The fixed-orbit lower estimate
in \eqref{eq:two-sided} answers the optimality question in
\cite[Remark~1.5]{Nguyen}.

At $14\pi$ Jin's manuscript \cite[Theorem~1.1]{Jin} states
$\|u(t)\|\le C(1+t)^{-1/2}$ uniformly for all small data in
\eqref{eq:kdv} and leaves optimality open.
Jin uses a periodic correction on $M^\perp$ and verifies that the
quadratic boundary trace is nonzero at twice the oscillation frequency.
The energy loss estimate in \cite[Proposition~4.1]{Jin} uses a late
observation interval to obtain a quartic lower bound. We compare
boundary traces on consecutive periods. At this length we
identify the exponential exceptions, prove a matching lower bound
off the graph, realize the three positive limits and determine the
uniform optimum.

The endpoint phases in \eqref{eq:phase} differ between $\cN^2$
and the even-dimensional part of $\cN^3$. Both have the same
power law off the graph as the mixed part of $\cN^3$.
The controllability problem of \cite{NX} allows a boundary
input. For the unforced equation at nearby lengths $L\ne L_0$,
Niu and Xiang \cite[Theorems~1.4, 1.6 and Remark~1.8]{NXnear}
study invariant manifolds and the quadratic dependence of the
exponential rate on the distance to $L_0\in\cN$.
At the critical length itself the linear rate on $M$ vanishes.
The slow rate is determined by the quadratic response.

\subsection{The mechanism of dissipation}
At a fixed critical length the linear frequencies are commensurable.
We solve the quadratic and cubic forced equations over a common
period, keeping every resonant projection in the amplitude equation.
The only resonant quadratic drift changes the common time
parameter of the rotations. This accounts for the mixed stationary and
oscillatory resonance noted in \cite[Remark~2.6]{Nguyen}.
The quadratic boundary trace has a strictly positive mean square
for each nonzero undamped motion. Indeed the largest occupied
positive frequency contributes alone at its double. A purely
stationary motion contributes at frequency zero. The linear evolution
of the remainder in $M^\perp$ after the polynomial correction can
produce a trace that partly cancels the quadratic one. Subtracting
the observations on consecutive periods controls the remainder.
The error estimate is in $L^2$ of time, the space in which
the exact energy identity measures the loss.

There are two arithmetic inputs to the proof of nonvanishing.
For the same $A\in\Q$ and $0\ne B\in\Q$, the cubics $x^3-Ax+B$
and $x^3-Ax+hB$ cannot both split over $\Q$ if $h=2$ or $3$
(Proposition~\ref{prop:cubics}). Here $A=3N$ is fixed. We prove this
on two elliptic quotients for each $h$. We use the complex Schanuel theorem
\cite[Theorem~1.1]{Schanuel} to distinguish exponential phases
of nonsplit cubics. Section~\ref{sec:input} states the
precise imported assertion. For Theorem~\ref{thm:main} its only
use is to prove nonvanishing at each doubled frequency, with at
most three arguments at a time. At individual lengths one can
instead verify these finitely many inequalities directly, as in
Section~\ref{sec:finite}. The exact
energy identity then determines the radial part of the cubic
flow. To realize even unstable limiting amplitudes we solve the
period recurrence with conditions at both ends of a finite range
of indices and take a limit.

\noindent\textbf{Organization.}
Sections~\ref{sec:linear}--\ref{sec:observation} derive the
quadratic observation and establish \eqref{eq:test} using
Appendix~\ref{sec:arithmetic} and \cite[Theorem~1.1]{Schanuel}.
Section~\ref{sec:stability}
proves the dichotomy. Sections~\ref{sec:sharp}--\ref{sec:actions}
determine the uniform coefficient, construct rotating profiles and
treat the first mixed case. Section~\ref{sec:finite} and
Appendix~\ref{sec:bases} give the independent verifications.

\noindent\textbf{Conventions and notation.}
We use the complexification of $H$ in spectral calculations, with
inner product linear in the first variable. A prime on a spatial
function denotes $\partial_x$. We use $|\cdot|$ for the norm
induced on $M$ and for Euclidean norms in coordinates.
We write $a\lesssim b$ if $a\le Cb$ for a positive constant,
and $a\asymp b$ for bounds in both directions. The constants
in $O_{u_0}$ may depend on the individual trajectory.

\section{Energy solutions and the undamped spectrum}\label{sec:linear}
The boundary derivative in the energy identity is an observation
in $L^2$ of time. We first construct it for forced linear solutions.
The same estimates will control the errors in the nonlinear
approximation.

\subsection{The evolution and its boundary trace}
Write $A u=-u'-u'''$ on $H=L^2(0,L)$, with
\[
 D(A)=\{u\in H^3(0,L): u(0)=u(L)=u'(L)=0\}.
\]
On this domain put $\tr u=u'(0)$. Integration by parts gives
$A^*u=u'+u'''$ with the derivative condition at zero instead of $L$.
Indeed $u'+u'''\in H$ in distributions implies $u\in H^3$ by
integrating once and then using $u''+u\in H^1$.
The same argument and the closed graph theorem identify the graph
norm on $D(A)$ with an equivalent $H^3$ norm.
Both operators are dissipative, since
$2\operatorname{Re}\ip{Au}{u}=-|\tr u|^2$ and the adjoint has
the analogous loss at $L$. Thus the densely defined closed operator
$A$ generates a contraction semigroup $S(t)$ by the
Lumer--Phillips theorem.

For $T>0$ put
\[
 \cX_T=C([0,T];H)\cap L^2(0,T;H^1_0(0,L))
\]
with the sum norm. The following estimates hold for real and complex data.
\begin{lemma}\label{lem:linear}
For $u_0\in H$ and $f\in L^1(0,T;H)$ the mild solution
$u(t)=S(t)u_0+\int_0^t S(t-s)f(s)\dd s$ belongs to $\cX_T$.
Its trace $\tr u$, defined by continuous extension, satisfies
\begin{align}
 \|u\|_{\cX_T}+\|\tr u\|_{L^2(0,T)}
 &\le C_T\big(\|u_0\|+\|f\|_{L^1(0,T;H)}\big), \label{eq:forced}\\
 \|u(t)\|^2+\int_0^t|\tr u(s)|^2\dd s
 &=\|u_0\|^2+2\operatorname{Re}\int_0^t\ip{f(s)}{u(s)}\dd s .
 \label{eq:lin-energy}
\end{align}
The constants in \eqref{eq:forced} are bounded on bounded time intervals.
\end{lemma}
\begin{proof}
For data in $D(A)$ and smooth forcing, differentiation gives
\eqref{eq:lin-energy} and
\[
 \frac{d}{dt}\int_0^L x|u|^2\dd x
   =\|u\|^2-3\|u_x\|^2+2\operatorname{Re}\ip{f}{xu}.
\]
Integrate and use $\|u\|_{C([0,T];H)}\le\|u_0\|+\|f\|_{L^1(0,T;H)}$.
The resulting estimate for differences gives the asserted extension
by density and preserves \eqref{eq:lin-energy}.
\end{proof}

We use the symmetric bilinear map $\Bilin(u,v)=-\partial_x(uv)/2$.
The one-dimensional inequality
$\|u\|_\infty\le C\|u\|^{1/2}\|u_x\|^{1/2}$ gives
\begin{equation}\label{eq:bil}
 \|\Bilin(u,v)\|_{L^1(0,T;H)}
 \le C T^{1/4}\|u\|_{\cX_T}\|v\|_{\cX_T}.
\end{equation}
Here we apply H\"older's inequality in time to $uv_x$ and $vu_x$.
An energy solution of \eqref{eq:kdv} is the mild solution with
$f=\Bilin(u,u)$ in every $\cX_T$. In particular the right Neumann
condition is part of the generator.

\begin{proposition}\label{prop:wp}
Every real $u_0\in H$ determines a unique global energy solution,
and for all $t\ge0$
\begin{equation}\label{eq:energy}
 \|u(t)\|^2+\int_0^t |\tr u(s)|^2\dd s=\|u_0\|^2.
\end{equation}
For each fixed $T>0$ the state in $\cX_T$ and the trace in $L^2(0,T)$
depend locally Lipschitz continuously on $u_0$, and real analytically
near zero.
\end{proposition}
\begin{proof}
By \eqref{eq:forced} and \eqref{eq:bil} the integral equation is
a contraction on a ball of radius $2 C_T\|u_0\|$ for a time bounded
below on bounded sets of data. Uniqueness in the full class follows
by applying the difference estimate on short subintervals.
Since $\ip{\Bilin(u,u)}u=0$ for real $u\in H^1_0$, \eqref{eq:lin-energy}
gives \eqref{eq:energy} and permits indefinite continuation.
Iterating the contraction estimate on the resulting finite partition
of $[0,T]$ gives Lipschitz dependence on bounded sets, including the
trace by \eqref{eq:forced}.
For fixed $T$ the equation has the form $u-S(\cdot)u_0-\mathcal V(u,u)=0$
with $\mathcal V$ continuous bilinear. Since $\mathcal V(u,u)$ is
quadratic, the derivative of the left side in $u$ at zero is the
identity on $\cX_T$. Analyticity follows from the analytic implicit
function theorem and the bounded trace map of Lemma~\ref{lem:linear}.
\end{proof}

We record a consequence for later comparison. Suppose $U$ solves
$U_t=AU+\Bilin(U,U)+f$ on $[0,T]$ with
$\|U\|_{\cX_T}+\|u\|_{\cX_T}$ sufficiently small. Put
$w=u_0-U(0)$ and $v=u-U$. Subtracting the equations and absorbing
the bilinear difference first gives
$\|v\|_{\cX_T}\le C_T(\|w\|+\|f\|_{L^1 H})$. A second use of
\eqref{eq:forced} yields
\begin{align}
 &\|v-S(\cdot)w\|_{\cX_T}
       +\|\tr(v-S(\cdot)w)\|_{L^2(0,T)}\notag\\
 &\hspace{12mm}\le C_T\left[
   (\|U\|_{\cX_T}+\|u\|_{\cX_T})\|w\|+\|f\|_{L^1 H}\right].
 \label{eq:comparison}
\end{align}

\subsection{The common period and the stable complement}\label{sec:modes}
We now describe the frequencies which the linear trace misses.
Rosier's overdetermined eigenvalue problem
\cite[Lemma~3.5]{Rosier} gives the critical lengths. We give the
formulas for the forward generator to fix the phases used below.

For $L\in\cN$ let $N=3(L/(2\pi))^2$ and $\rho=\sqrt{3N}$.
For each ordered positive pair $(k,l)$ with $k^2+kl+l^2=N$ put
\begin{equation}\label{eq:waves}
 \begin{split}
 (q_1,q_2,q_3)&=\rho^{-1}(-2k-l,k-l,k+2l),\\
 P_{kl}&=(2k+l)(k-l)(k+2l),\qquad p=P_{kl}/\rho^3 .
 \end{split}
\end{equation}
Denote the set of these signed frequencies by $\Omega$, and its
positive part by $\Omega_+$. For $p>0$ define
\begin{equation}\label{eq:mode}
 a_j=q_{j+2}-q_{j+1},\qquad
 \psi_p(x)=\sum_{j=1}^3 a_j\ee^{\ii q_jx},\qquad
 \psi_{-p}=\ol{\psi_p},
\end{equation}
with cyclic subscripts. For $0\in\Omega$ use $\phi=1-\cos x$.

\begin{lemma}\label{lem:modes}
The eigenvalues of $A$ on the imaginary axis are the simple
eigenvalues $-\ii p$, $p\in\Omega$, with eigenfunctions
\eqref{eq:mode} and $\phi$ at zero. The real span $M$ of the real
and imaginary parts reduces $S(t)$. Its restriction $R(t)$ to $M$
is orthogonal with period $T_*=2\pi\rho^3$.
The orthogonal complement is exponentially stable.
\end{lemma}
\begin{proof}
An eigenfunction $f$ at $-\ii p$ has $f'(0)=0$ by dissipation.
Its zero extension to the real line satisfies
$(\partial_x^3+\partial_x-\ii p)f=f''(0)\delta_0-f''(L)\delta_L$.
Neither second derivative vanishes by ODE uniqueness. Its entire
Fourier transform therefore has multiplier identity
\[
 \ii(\xi-\xi^3-p)\widehat f(\xi)=f''(0)-f''(L)\ee^{-\ii L\xi}.
\]
The zeros on the right are simple and have a common imaginary part.
The three cubic roots are thus distinct and real, since their sum
is zero. Their consecutive gaps are $2\pi k/L,2\pi l/L$.
The sum of their pairwise products is $-1$, which gives
\eqref{eq:waves}. Conversely those three roots satisfy
$q_j-q_j^3=p$, and the three endpoint phases agree. Since
$\sum a_j=\sum a_jq_j=0$, \eqref{eq:mode} satisfies all four
homogeneous boundary conditions. The case $k=l$ gives $\phi$.
The gaps recover the ordered pair uniquely. The two conditions at
zero leave one degree of freedom and a contraction has no nontrivial
Jordan chain on the imaginary axis. Each eigenfunction also belongs
to $D(A^*)$ with $A^*f=\ii p f$. This proves orthogonality of the
distinct modes and the reducing property. The period follows from
$P_{kl}\in\Z$.

For $t>0$ the operator $S(t)$ is compact. Given bounded $u_j$,
choose $s_j\in[t/3,2t/3]$ with $S(s_j)u_j$ bounded in $H^1_0$
by \eqref{eq:forced}. Pass to a subsequence on which $s_j$ converges
and $S(s_j)u_j$ converges in $H$. Strong continuity and contraction
give convergence at $t$. If the restriction of $S(t)$ to $M^\perp$
had spectral radius one, it would have a nonzero finite-dimensional
eigenspace at a multiplier of modulus one. This space is invariant
under all $S(s)$, and the restricted continuous semigroup is a matrix
exponential. Its generator would have an imaginary eigenvalue in
$M^\perp$, a contradiction. The spectral radius formula and
contraction now give exponential decay.
\end{proof}

The same argument gives exponential stability of the whole linear
semigroup when $L\notin\cN$. At a critical length fix a multiple
$T$ of $T_*$ so large that
\begin{equation}\label{eq:B}
 B=S(T)|_{M^\perp},\qquad \|B\|<1/4 .
\end{equation}
Use $P,Q$ for the orthogonal projections onto $M,M^\perp$.
We write $z\in M$ as
\begin{equation}\label{eq:expansion}
 z=c\phi+\sum_{p\in\Omega_+}(z_p\psi_p+\ol{z_p}\,\ol{\psi_p}),
 \qquad
 |z|^2=X+\sum_{p\in\Omega_+}Y_p,
 \quad X=\tfrac{3L}2 c^2,\quad Y_p=12L|z_p|^2.
\end{equation}
Here and below $c=c(z)$ and $X$ are zero when $0\notin\Omega$,
and the stationary term is omitted. In fact the exponentials within
one mode are orthogonal, and $\sum a_j^2=6$ since
$\sum q_j^2=2$ and $a_j^2=4-3q_j^2$.
The action of $R(t)$ on $z_p$ is multiplication by $\ee^{-\ii pt}$.

\section{Polynomial approximation over one period}\label{sec:reduction}
The trace in \eqref{eq:energy} vanishes on every linear solution
$R(t)z$. To find its first nonzero term we solve the forced equations
on each temporal harmonic. At a resonance we keep the resonant
projection in the equation for $z$. This permits a periodic
correction even when the full forced equation has a growing solution.

\subsection{The quadratic and cubic equations}
Write $A_M=A|_M$. For a homogeneous polynomial $F:M\to H$ expand
\begin{equation}\label{eq:harmonics}
 F(R(t)z)=\sum_\sigma \ee^{-\ii\sigma t}F_\sigma(z),\qquad
 F_\sigma(z)=\frac1T\int_0^T \ee^{\ii\sigma t} F(R(t)z)\dd t ,
\end{equation}
where $\sigma$ ranges over the finitely many sums of frequencies
of the indicated degree. In the complex space let $P_\sigma$ be
the orthogonal projection onto $\ker(-\ii\sigma-A)$, with value zero
if $\sigma\notin\Omega$. Define
\begin{equation}\label{eq:homological}
 K(z)=\sum_\sigma P_\sigma F_\sigma(z),\qquad
 H_F(z)=\sum_\sigma(-\ii\sigma-A)^{-1}_{\perp}
                    (I-P_\sigma)F_\sigma(z),
\end{equation}
where the inverse is taken on the orthogonal complement of the
kernel. On $QH$ it is
$\int_0^\infty\ee^{\ii\sigma t} S(t)\dd t$ by exponential decay,
and on the other eigenspaces it is scalar division. In particular
the inverse maps into $D(A)$. Conjugate terms give real maps on $M$.
By \eqref{eq:harmonics},
\begin{equation}\label{eq:homol}
 K(R(t)z)=R(t)K(z),\qquad
 D H_F(z) A_Mz-A H_F(z)=F(z)-K(z).
\end{equation}

We apply \eqref{eq:homological} twice, writing $K_j,H_j$ for the
two outputs with the following inputs.
\begin{equation}\label{eq:inputs}
 F_2(z)=\Bilin(z,z),\qquad
 F_3(z)=2\Bilin(z,H_2(z))-D H_2(z)K_2(z).
\end{equation}
Put $W(z)=z+H_2(z)+H_3(z)$. Locally every state $u$ has unique
coordinates
\begin{equation}\label{eq:coords}
 u=W(z)+w,\qquad z\in M,\quad w\in QH,
\end{equation}
since $PW$ has derivative $I$ at zero. For $z$ small denote by
$Z(s,z)$ the solution on $[0,T]$ of
\begin{equation}\label{eq:model}
 \dot Z=A_M Z+K_2(Z)+K_3(Z),\qquad Z(0)=z .
\end{equation}
The size restriction ensures $Z(s,z)=R(s)z+O(|z|^2)$ uniformly
on this interval. Define the boundary functions
\begin{equation}\label{eq:obs}
 (\Obs w)(s)=\tr S(s)w,\quad
 G(z)(s)=\tr H_2(R(s)z),\quad
 \cD(z)=\frac1T\int_0^T |G(z)(s)|^2\dd s .
\end{equation}
The polynomial $\cD$ is homogeneous of degree four, is invariant
under $R$, and is independent of the period multiple chosen in
\eqref{eq:B}.

The following estimate measures the error in both the state and
the quantity which dissipates its energy.
\begin{lemma}\label{lem:one}
For small $u_0=W(z)+w$ put
$\epsilon(z,w)=|z|^4+(|z|+\|w\|)\|w\|$.
On $[0,T]$ the solution of \eqref{eq:kdv} satisfies
\begin{align}
 u(s)&=W(Z(s,z))+S(s)w+O(\epsilon(z,w))\quad\text{in }\cX_T,
 \label{eq:one-state}\\
 \tr u&=\Obs w+G(z)
      +O\big(|z|^3+(|z|+\|w\|)\|w\|\big)
         \quad\text{in } L^2(0,T).\label{eq:one-trace}
\end{align}
If $(z_+,w_+)$ are the coordinates at $T$, then
\begin{equation}\label{eq:one-map}
 z_+=Z(T,z)+O(\epsilon(z,w)),\qquad
 w_+=Bw+O(\epsilon(z,w)).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:homol} and \eqref{eq:inputs} the terms of degrees one
through three cancel in the differential residual. Since the
coefficients of $H_2,H_3$ belong to $D(A)$, we obtain
\begin{equation*}\tag{3.10a}\label{eq:residual}
 DW(z)[A_Mz+K_2(z)+K_3(z)]-AW(z)-\Bilin(W(z),W(z))=O_H(|z|^4).
\end{equation*}
We apply \eqref{eq:comparison} with
$U(s)=W(Z(s,z))$. Since $\tr Z=0$, the trace of $U$ is
$G(z)+O(|z|^3)$ in $L^2(0,T)$. At the endpoint use the locally
Lipschitz inverse of $PW$ and $PS(T)w=0$.
\end{proof}

\subsection{The resonant quadratic term}\label{sec:rotation}
The quadratic term in \eqref{eq:model} changes the common time
parameter of the linear rotations. A time shift $\theta$ multiplies
each $z_p$ by $\ee^{-\ii p\theta}$. The calculation also gives the spatial forcing
used to evaluate $G$.

For $p>0$ in $\Omega$ set
\begin{equation}\label{eq:primitive}
 V_p(x)=\sum_j \frac{a_j}{q_j}\ee^{\ii q_j x},\qquad
 V_{-p}=-\ol{V_p},\qquad d_p=V_p(0),\quad d_{-p}=-d_p.
\end{equation}
Thus $V_p'=\ii\psi_p$ for both signs. Each $d_p$ is nonzero.
Indeed $d_p=0$ for $p>0$ would give
$\sum_j a_j(1/q_j,1,q_j)=0$ by \eqref{eq:mode}.
Multiplying column $j$ by $q_j\ne0$ gives an invertible Vandermonde
matrix, whereas the $a_j$ are nonzero.
For any integer multiple $\sigma$ of $\rho^{-3}$ put
$\alpha_\sigma=\exp(-2\pi\ii\rho^3\sigma/3)$.
Since $P_{kl}\equiv-(k-l)\pmod 3$, \eqref{eq:waves} gives
\begin{equation}\label{eq:phase}
 \ee^{\ii q_j L}=\alpha_p,\qquad
 V_p(L)=\alpha_p d_p,\qquad
 \alpha_p\alpha_q=\alpha_{p+q}.
\end{equation}

\begin{proposition}\label{prop:rotation}
For every $z\in M$,
\begin{equation}\label{eq:rotation}
 K_2(z)=\tfrac32 c(z) A_M z .
\end{equation}
If $0\in\Omega$, the time mean of $G(z)$ is $-Lc(z)^2/2$.
If $0\notin\Omega$ its time mean is zero.
\end{proposition}
\begin{proof}
We distinguish the three possible products in $F_2$.

\paragraph{Two oscillating factors.}
Let $p,q\in\Omega\setminus\{0\}$, $\sigma=p+q$.
A particular solution of
\[
 (\partial_x^3+\partial_x-\ii\sigma)u=\Bilin(\psi_p,\psi_q)
\]
is
\begin{equation}\label{eq:particular}
 \chi_{pq}=\tfrac16 V_p V_q .
\end{equation}
Indeed for spatial wavenumbers $r,s$ from the two factors
we have $r+s-(r+s)^3-\sigma=-3rs(r+s)$.
This verifies \eqref{eq:particular} also when $r+s=0$.
The endpoint derivatives of $\chi_{pq}$ vanish and its endpoint
values are $d_pd_q(1,\alpha_\sigma)/6$.

At $\sigma=0$ subtract the constant $\chi_{pq}(0)$. When
$\sigma\in\Omega\setminus\{0\}$ subtract a linear combination of
two distinct spatial exponentials for $\sigma$, chosen to have
value $\chi_{pq}(0)$ and derivative zero at $0$.
By \eqref{eq:phase} the two conditions at $L$ then hold as well.
In either case we have a solution in $D(A)$ with left derivative zero.
The resonant projection of the forcing vanishes by adjointness.
Subtracting the kernel projection of the solution leaves the trace
unchanged. Thus these products give no resonant drift and their
zero harmonic gives no observation.

\paragraph{Two stationary factors.}
If $0\in\Omega$ then $L=2\pi n$ for an integer $n$. The function
\begin{equation}\label{eq:w00}
 w_{00}(x)=\tfrac12(x-L)\sin x+\tfrac1{12}(\cos 2x-1)
\end{equation}
belongs to $D(A)$, satisfies $-Aw_{00}=\Bilin(\phi,\phi)$,
and has $w_{00}'(0)=-L/2$. This gives the asserted mean and again
the resonant projection is zero.

\paragraph{One stationary and one oscillating factor.}
Take $p>0$. All $q_j$ are multiples of $1/n$. None of their
differences has absolute value one. Indeed $k=n$ or $l=n$ in
$k^2+kl+l^2=3n^2$ implies $k=l=n$, while $k+l=n$ is impossible.
Thus each shifted exponential $\ee^{\ii(q_j\pm1)x}$ in
$-(\phi\psi_p)'$ is orthogonal in $L^2(0,L)$ to every
$\ee^{\ii q_k x}$ in $\psi_p$.
Thus only $-\psi_p'$ contributes to the projection
$P_p[-(\phi\psi_p)']=-\ii\mu_p\psi_p$, where
\begin{equation}\label{eq:mu-p}
 \mu_p=\frac16\sum_j a_j^2 q_j=\frac32 p.
\end{equation}
Here $a_j^2=4-3q_j^2$ and $\sum q_j^3=-3p$.
Conjugating gives the negative frequency and proves
\eqref{eq:rotation}.
\end{proof}

\section{Which interactions reach the boundary?}\label{sec:observation}
The trace of \eqref{eq:particular} is zero. Its boundary values,
however, require a homogeneous correction, and this correction can
have a nonzero trace. We relate vanishing of this derivative to
rational splitting of a cubic. For the second harmonic considered
in \cite[Proposition~3.1]{Nguyen}, we compare the two phase
conventions after Proposition~\ref{prop:det}.

\subsection{The external input and the doubled response}\label{sec:input}
We use the complex Schanuel theorem in OpenAI's December 11, 2026
release \cite[Theorem~1.1]{Schanuel}. For a finite complex tuple
$(u_j)$ the transcendence degree of $\Q(u_j,\exp u_j:j=1,\ldots,r)$
is at least $\dim_\Q\operatorname{span}_\Q\{u_1,\ldots,u_r\}$.
We need the case of rationally linearly independent entries, with
lower bound $r$. The corresponding Lean declaration is
\texttt{OAI.NumberTheory.Transcendence.schanuel}
\cite{FormalSchanuel}.
The Schanuel section of Sutherland's posted record \cite{Verification}
reports checks of this external theorem. We have not replayed its
proof locally. Those checks do not cover the KdV argument.

\begin{lemma}\label{lem:phase}
Assume the external theorem above. For finitely many algebraic numbers $b_j$, write
$b_j=c_j+\sum_{\ell=1}^k m_{j\ell}t_\ell$ with $c_j\in\Q$,
$m_{j\ell}\in\Z$, and $1,t_1,\ldots,t_k$ rationally linearly
independent and algebraic. Then $\pi$ and all $\exp(2\pi\ii t_\ell)$ are
algebraically independent over $\ol\Q$. Thus each $\exp(2\pi\ii b_j)$
is a root of unity times a Laurent monomial in these variables.
In particular the exponentials for distinct cosets modulo $\Q$
are linearly independent over $\ol\Q$.
\end{lemma}
\begin{proof}
Such a representation follows by choosing a rational basis containing
$1$ and dividing the other basis elements by a common denominator.
Apply the stated theorem to $2\pi\ii,2\pi\ii t_1,\ldots,2\pi\ii t_k$.
The arguments contribute at most one to the transcendence degree
and the first exponential equals one. This gives the independence,
and distinct cosets have distinct exponent vectors.
\end{proof}

For every $\sigma$ with $\rho^3\sigma\in\Z$ define
\begin{equation}\label{eq:cubic}
 C_\sigma(r)=r^3-3Nr+\rho^3\sigma .
\end{equation}
We define the interaction response only for sums $\sigma=p+q$
with $p,q\in\Omega\setminus\{0\}$. For such a sum with
$\sigma\ne0$ and $\sigma\notin\Omega$ let $h_\sigma$ solve
\begin{equation}\label{eq:h}
 h_\sigma'''+h_\sigma'-\ii\sigma h_\sigma=0,\qquad
 h_\sigma(0)=-1,\quad h_\sigma(L)=-\alpha_\sigma,\quad
 h_\sigma'(L)=0.
\end{equation}
The boundary map on the three-dimensional solution space is
invertible by Lemma~\ref{lem:modes}. Put
$\Gamma_\sigma=h_\sigma'(0)$ in this case, and
$\Gamma_\sigma=0$ for the remaining sums ($\sigma=0$ or $\sigma\in\Omega$).
By \eqref{eq:particular} and the resonant construction
in Proposition~\ref{prop:rotation} the coefficient of the
observation from the ordered pair $(p,q)$ is
$\Gamma_\sigma d_p d_q/6$.

Write $\beta_p=\Gamma_{2p}d_p^2/6$ for the doubled coefficient.
We separate the spectral exclusions from the nonvanishing of this
coefficient.
\begin{proposition}\label{prop:det}
For each $p\in\Omega\setminus\{0\}$ neither $C_{2p}$ nor $C_{3p}$
splits over $\Q$. In particular,
\begin{equation}\label{eq:noharmonic}
 2p,3p\notin\Omega .
\end{equation}
For any nonzero sum $\sigma$ of two nonzero signed frequencies,
splitting of $C_\sigma$ over $\Q$ implies $\Gamma_\sigma=0$.
Assuming the external complex Schanuel theorem, the converse holds
as well, and $\beta_p\ne0$ for every $p\in\Omega\setminus\{0\}$.
\end{proposition}
\begin{proof}
For $p\in\Omega\setminus\{0\}$ the roots of $C_p$ are the three
integers $\rho q_j$ in \eqref{eq:waves}. Proposition~\ref{prop:cubics}
applied with $A=3N$ and $B=\rho^3p\ne0$ excludes splitting of
$C_{2p}$ and $C_{3p}$. Every frequency in $\Omega$ has a split
cubic, so \eqref{eq:noharmonic} follows without a transcendence
hypothesis.

If $C_\sigma$ splits, its three roots are integers by monicity.
All are congruent to $-\rho^3\sigma$ modulo three since
$r^3\equiv r\pmod3$. There are at least two distinct roots as
$N>0$. The corresponding exponentials
$\exp(\ii r x/\rho)$ have the common endpoint phase
$\alpha_\sigma$. As in the proof of Proposition~\ref{prop:rotation},
a linear combination has the two values in \eqref{eq:h} and
both derivatives zero. This gives $\Gamma_\sigma=0$,
including the case of a repeated root.

Suppose $C_\sigma$ does not split. Its roots $r_1,r_2,r_3$
are distinct, since a repeated root of a rational cubic is rational.
Also $\sigma\notin\Omega$ by \eqref{eq:waves}. Write
\begin{equation*}\tag{4.3a}\label{eq:phases}
 E_j=\exp(2\pi\ii r_j/3),\qquad x_j=E_j/\alpha_\sigma,\qquad
 A_j=r_{j+2}-r_{j+1}.
\end{equation*}
The factor $1/3$ follows from $L/\rho=2\pi/3$.
The coefficients of $h_\sigma$ in the exponential basis solve
the system with columns $(1,x_j,r_j x_j)^{\mathsf t}$ and
right side $(-1,-1,0)^{\mathsf t}$. Put
\begin{equation*}\tag{4.3b}\label{eq:det-terms}
 D_\pm^{\,\circ}=\sum_j A_j x_j^{\pm1},\qquad
 B^{\circ}=\sum_j r_j A_j(x_j+x_j^{-1}).
\end{equation*}
Since $x_1x_2x_3=1$, the determinant is $D_-^{\,\circ}$.
The numerator for coefficient $j$ is
$-A_j/x_j+r_{j+2}x_{j+2}-r_{j+1}x_{j+1}$.
Taking the derivative at zero and conjugating gives
\begin{equation}\label{eq:det}
 \Gamma_\sigma=-\frac{\ii B^\circ}{\rho D_-^{\,\circ}},
 \qquad
 \rho^2|\Gamma_\sigma|^2=
 \frac{(B^\circ)^2}{D_+^{\,\circ}D_-^{\,\circ}} .
\end{equation}
Indeed conjugation permutes the roots and inverts the $x_j$
after the same permutation. The signs from the cyclic differences
cancel in the quotient.

We now use the external theorem to prove the converse.
For an irreducible cubic the six numbers $\pm r_j/3$ are distinct
modulo $\Q$. A rational sum of two different roots would make the
third rational. A rational difference $r_i-r_j$ would give a
quadratic equation over $\Q$ for $r_j$ by subtraction.
Thus $B^\circ\ne0$ by Lemma~\ref{lem:phase}, since all coefficients
are nonzero. When there is just one rational root $r_1$, it is
a nonzero integer with $x_1=1$. The contribution $2r_1 A_1$
is the only one in the rational coset, and Lemma~\ref{lem:phase} gives
$B^\circ\ne0$. For one cubic only three arguments of the complex
Schanuel theorem suffice since $r_1+r_2+r_3=0$.

Thus \eqref{eq:det} gives $\Gamma_\sigma\ne0$ for a nonsplit cubic.
Applying this to $C_{2p}$ for $p\in\Omega\setminus\{0\}$ gives
$\Gamma_{2p}\ne0$, hence $\beta_p\ne0$ since $d_p\ne0$.
\end{proof}

For comparison take $\sigma=2p_m$ with $p_m\ne0$ in the notation of
\cite[(1.11)--(1.13)]{Nguyen}. The phase $E_j$ in \eqref{eq:phases}
agrees with the spatial scaling immediately after \cite[(3.22)]{Nguyen}.
The quotient \eqref{eq:det} uses $x_j=E_j/\alpha_\sigma$.
In \cite[(1.13)]{Nguyen}, $s_m$ is $\alpha_\sigma^{-1}B^\circ$
with $B^\circ$ in \eqref{eq:det-terms} evaluated at
$x'_j=E_j^3/\alpha_\sigma$ in place of $x_j$. Since
$\alpha_\sigma^3=1$,
\[
 \alpha_\sigma^{-1}\big(x'_j+(x'_j)^{-1}\big)
    =\alpha_\sigma E_j^3+E_j^{-3}.
\]
For an integer root this factor is $1+\alpha_\sigma\ne0$.
In the irreducible case the six signed exponents remain distinct
modulo $\Q$ after multiplication by three. Thus the same application
of Lemma~\ref{lem:phase} gives $s_m\ne0$ for every $p_m\ne0$ under
the external hypothesis, as asked in \cite[Remark~1.5]{Nguyen}.

\subsection{The mixed trace and the full quartic form}\label{sec:quartic}
It remains to calculate the trace when the two factors are
$\phi$ and $\psi_p$. This interaction produces both a rotation
and a loss, and the coefficient of the loss will distinguish
the limiting amplitudes at $14\pi$.

Assume $0\in\Omega$ and $p\in\Omega_+$. Write $\Delta_p=4-27p^2$,
the positive discriminant of $x^3-x+p$.
In the coefficient of $c z_p$ in $H_2$, the resonant projection has
been subtracted, so the equation has right hand side
$-(\phi\psi_p)'+\ii\mu_p\psi_p$. The terms involving
$\exp(\ii q_jx)$ have the particular solution
\[
 -\ii\sum_j \frac{a_j(q_j-\mu_p)}{1-3q_j^2}\,x\ee^{\ii q_jx}.
\]
All other terms have a particular solution with $L$-periodic
derivative, since the shifted frequencies $q_j\pm1$ are
nonresonant integer multiples of $2\pi/L$. Homogeneous solutions
also have $L$-periodic derivative here. The spatial coefficient of
$cz_p$ in $H_2$ has derivative zero at $L$. Its derivative at $0$ is therefore
\begin{equation}\label{eq:mixedtrace}
 -L\sum_j\frac{q_j a_j(q_j-\mu_p)}{1-3q_j^2}
   =\frac{L}{\sqrt{\Delta_p}}\sum_j a_j^2q_j(q_j-\mu_p)
   =\frac{L\sqrt{\Delta_p}}2.
\end{equation}
Indeed $(1-3q_j^2)a_j=-\sqrt{\Delta_p}$ in the increasing root
order, and $\sum a_j^2q_j^2=2$ follows from $\sum q_j^4=2$.
Now use \eqref{eq:mu-p}.

For the full observation, write $z_{-p}=\ol{z_p}$.
In the sum below the index $\sigma$ runs over distinct positive
sums of two nonzero signed frequencies, and the inner sum is ordered.
\begin{theorem}\label{thm:flux}
Assume \eqref{eq:test}. With the normalization \eqref{eq:expansion}, the mean square boundary
trace of the quadratic correction is
\begin{equation}\label{eq:D}
 \cD(z)=\frac{X^2}{9}
 +\sum_{p\in\Omega_+} b_p X Y_p
 +2\sum_{\sigma>0}\left|
  \frac{\Gamma_\sigma}{6}
  \sum_{\substack{p+q=\sigma\\p,q\in\Omega\setminus\{0\}}}
       d_p d_q z_p z_q\right|^2,
 \qquad b_p=\frac{4-27p^2}{36}.
\end{equation}
There are constants $0<D_-\le D_+<\infty$ such that
\begin{equation}\label{eq:coercive}
 D_-|z|^4\le\cD(z)\le D_+|z|^4\qquad(z\in M).
\end{equation}
On the subspace supported by a single conjugate pair and the
stationary mode if present, the last sum in \eqref{eq:D} reduces to
$\delta_p Y_p^2$, where
\begin{equation}\label{eq:delta}
 \delta_p=\frac{|\beta_p|^2}{72L^2}>0.
\end{equation}
\end{theorem}
\begin{proof}
The constant term in $G$ is given by Proposition~\ref{prop:rotation}.
The mixed terms from \eqref{eq:mixedtrace} occur at $\pm p\in\Omega$.
At any such frequency $\sigma$ that is also a sum of two nonzero
signed frequencies, $\Gamma_\sigma=0$. Thus products of two oscillating
factors contribute nothing at the mixed frequencies.
Parseval's identity over $[0,T]$ gives \eqref{eq:D},
including the factor two for each conjugate pair.
If $z$ has a nonzero oscillating component, let $p$ be the largest
positive frequency in its support. The coefficient at $2p$ is
exactly $\beta_p z_p^2\ne0$ by \eqref{eq:test} and $d_p\ne0$.
Otherwise $\cD(z)=X^2/9$. Compactness of the unit sphere in $M$
gives \eqref{eq:coercive}, with $D_-,D_+$ the minimum and maximum.
For a single pair substitute $Y_p=12L|z_p|^2$.
\end{proof}

\section{Energy loss and the two decay regimes}\label{sec:stability}
Sections~\ref{sec:stability}--\ref{sec:actions} assume \eqref{eq:test}.
For every critical length this follows from Proposition~\ref{prop:det}
with the external hypothesis. At a given length one can instead enclose
the solutions of \eqref{eq:h} at the positive doubles.
The spectral exclusions \eqref{eq:noharmonic} used in
Section~\ref{sec:onepair} follow from Proposition~\ref{prop:cubics}
alone.

\subsection{Uniform loss over two periods}
For $u_0=W(z)+w$ as in \eqref{eq:coords}, the stable remainder is
$w=Qu_0-QW(z)$. Its linear trace $\Obs w$ can partly cancel $G(z)$
over one period. Two consecutive periods suffice to estimate both terms.
There are constants
$k_1,k_2>0$ such that for all sufficiently small data
\begin{equation}\label{eq:loss}
 k_1(|z|^4+\|w\|^2)\le
 \|u_0\|^2-\|u(2T)\|^2\le
 k_2(|z|^4+\|w\|^2).
\end{equation}
Indeed, if $\|u_0\|\le\varepsilon$, the two traces translated
to $[0,T]$ are
\begin{equation}\label{eq:traces}
 \Obs w+G(z),\qquad \Obs Bw+G(z)
\end{equation}
up to errors of norm $C\varepsilon(|z|^2+\|w\|)$.
This follows from \eqref{eq:one-trace} and \eqref{eq:one-map},
since $R(T)=I$, $z_+=z+O((|z|+\|w\|)^2)$ and $G$ is quadratic.
Figure~\ref{fig:periods} shows how to estimate $\|w\|$ from the
difference in \eqref{eq:traces} and then recover the common term $G(z)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1mm,y=1mm,font=\small,
  trace/.style={draw=linkblue!82!black,fill=linkblue!4,line width=.55pt,
    rounded corners=1.4pt,minimum width=43mm,minimum height=11mm,align=center},
  estimatepanel/.style={draw=black!65,fill=black!2,line width=.55pt,
    rounded corners=1.4pt,minimum width=43mm,minimum height=23mm,align=center},
  flow/.style={draw=black!77,line width=.7pt,-{Stealth[length=2mm,width=1.6mm]}},
  tracelabel/.style={font=\sffamily\footnotesize\bfseries,text=linkblue!85!black}]
  \node[trace] (a) at (22,7) {$y_1=\Obs w+G(z)$};
  \node[trace] (b) at (22,-7) {$y_2=\Obs Bw+G(z)$};
  \node[estimatepanel] (c) at (75,0) {};
  \node[estimatepanel,fill=orange!6,draw=orange!45!black] (d) at (128,0) {};
  \node[tracelabel] at (22,16.5) {Leading traces};
  \node[tracelabel] at (75,16.5) {Subtract the traces};
  \node[tracelabel] at (128,16.5) {Recover the common term};
  \node at (75,5) {$y_1-y_2=\Obs(I-B)w$};
  \node at (75,-5) {$\|w\|\lesssim\|y_1-y_2\|$};
  \node at (128,5) {$G(z)=y_1-\Obs w$};
  \node at (128,-5) {$|z|^2\lesssim\|G(z)\|$};
  \draw[flow] (a.east) -- (c.west |- a.east);
  \draw[flow] (b.east) -- (c.west |- b.east);
  \draw[flow] (c.east) -- (d.west);
\end{tikzpicture}
\caption{Leading boundary traces on consecutive periods, translated
to $[0,T]$ and measured in $L^2(0,T)$.}\label{fig:periods}
\end{figure}

The difference of the expressions in \eqref{eq:traces} is
$\Obs(I-B)w$. By \eqref{eq:lin-energy},
\[
 \|\Obs v\|_{L^2(0,T)}^2
     =\|v\|^2-\|Bv\|^2\ge(1-\|B\|^2)\|v\|^2\qquad(v\in QH).
\]
Since $\|(I-B)w\|\ge(1-\|B\|)\|w\|$, the sum of the two norms
in \eqref{eq:traces} controls $\|w\|$ and thus $\|\Obs w\|_{L^2(0,T)}$.
It therefore controls $\|G(z)\|_{L^2(0,T)}\ge\sqrt{T D_-}|z|^2$.
The reverse bound follows by the triangle inequality. Absorption
of the errors and \eqref{eq:energy} give \eqref{eq:loss}.

For $z=0$ the loss in \eqref{eq:loss} is comparable to
$\|u_0\|^2$. For general small data,
$\|u_0\|^4\lesssim |z|^4+\|w\|^4\le |z|^4+\|w\|^2$ by \eqref{eq:coords}.
Thus, writing $E(t)=\|u(t)\|^2$ and applying \eqref{eq:loss} at time $t$, we have
$E(t+2T)\le E(t)-k E(t)^2$ for some $k>0$.
Taking reciprocals while the energy is positive, and using monotonicity
between endpoints, we obtain
\begin{equation}\label{eq:upper}
 E(t)\le\frac{C E(0)}{1+t E(0)}\qquad(t\ge0).
\end{equation}

\subsection{The exponentially stable manifold}
To get a lower estimate we first locate the exceptional initial
states. Let $\mathcal F$ be the time-$T$ solution map. By
Proposition~\ref{prop:wp} and \eqref{eq:B},
$D\mathcal F(0)=S(T)=P+BQ$. Thus
\begin{equation}\label{eq:F}
 \mathcal F(u)=Pu+BQu+f(u),\qquad f(0)=Df(0)=0,
\end{equation}
where $f$ is real analytic near zero. In the coordinates
\eqref{eq:coords} the exact time step is
\begin{equation*}\tag{5.4a}\label{eq:exact-step}
 u_+=\mathcal F(W(z)+w),\qquad
 z_+=(PW)^{-1}Pu_+,\qquad w_+=Qu_+-QW(z_+).
\end{equation*}

Fix $\eta\in(\|B\|,1)$, and for $v\in QH$ solve the equations
\begin{equation}\label{eq:LP}
 u_n=B^n v+\sum_{j=0}^{n-1} B^{n-1-j}Q f(u_j)
                    -\sum_{j=n}^\infty P f(u_j),\qquad n\ge0,
\end{equation}
in the space with norm $\sup_{n\ge0}\eta^{-n}\|u_n\|$.
The two summation operators on this space are bounded by geometric
series. The componentwise map given by $f$ is analytic on a small
ball, by its convergent power series and $f(0)=0$. The implicit
function theorem gives a unique small sequence, analytic in $v$,
with norm at most $C\|v\|$. It satisfies $u_{n+1}=\mathcal F(u_n)$,
$Qu_0=v$. Consequently
\begin{equation}\label{eq:fast}
 \fast=\{v+\gamma(v):v\in QH\text{ near }0\},\qquad
 \gamma(v)=Pu_0,\quad \gamma(0)=D\gamma(0)=0
\end{equation}
is an analytic graph. Every sufficiently small orbit with small
weighted sequence norm satisfies \eqref{eq:LP}, by summing the
two recurrence relations. This proves local invariance under the
whole semiflow, since by monotonicity the weighted norm of any
time translate does not increase.

For all small data, let
\[
 d(u)=Pu-\gamma(Qu),\qquad r(u)=|d(u)|.
\]
Near zero $r(u)$ is comparable to the distance to the graph by local
Lipschitz continuity. Invariance and \eqref{eq:F} give
\begin{equation}\label{eq:relative}
 |d(\mathcal F(u))-d(u)|\le C\|u\|r(u).
\end{equation}
Indeed the difference on the left before taking norms vanishes
on the graph and its derivative is $O(\|u\|)$, so one integrates
along the segment from $Qu+\gamma(Qu)$ to $u$.

\subsection{The slow trajectories}\label{sec:slow}
For the discrete states $u_n=u(nT)$ put $E_n=E(nT)$,
$r_n=r(u_n)$ and write $u_n=W(z_n)+w_n$.
We show that after an initial interval the stable error is of
fourth order relative to $r_n$.

The coordinate change \eqref{eq:coords} and \eqref{eq:fast} imply
$|z_n|\le C(r_n+\|w_n\|^2)$ and
$|r_n-|z_n||\le C(|z_n|^2+\|w_n\|^2)$.
Choose $b\in(\|B\|,1)$ and $\lambda<1$ sufficiently close to one
that $b<\lambda^4$. On shrinking the initial ball,
\eqref{eq:one-map} and \eqref{eq:relative} imply
\[
 \|w_{n+1}\|\le b\|w_n\|+C r_n^4,\qquad
 r_{n+1}\ge\lambda r_n .
\]
Iterating the first inequality and using
$r_j\le\lambda^{j-n}r_n$ for $j\le n$ yields
\begin{equation}\label{eq:tracking}
 \|w_n\|\le b^n\|w_0\|+C r_n^4
         \le C b^n\|u_0\|+C r_n^4 .
\end{equation}
If $r_0=0$, \eqref{eq:LP} already gives exponential decay.
Assume $r_0>0$ and let $n_0$ be the first nonnegative integer with
$(b/\lambda^4)^{n_0}\|u_0\|\le r_0^4$. Then
$n_0\le C(1+|\log r_0|)$, and for $n\ge n_0$ we have
\begin{equation}\label{eq:slow}
 \|w_n\|\le C r_n^4,\qquad |z_n|=r_n+O(r_n^2),\qquad
 E_n=r_n^2+O(r_n^3).
\end{equation}
For $0\le n\le n_0$ we have $r_0/2\le r_n\le 2r_0$.
In fact, up to the first exit from these inequalities,
\eqref{eq:relative} and \eqref{eq:tracking} give
\[
 \left|\log(r_n/r_0)\right|
 \le C\sum_{j<n}\|u_j\|
 \le C'(n_0 r_0+\|u_0\|).
\]
This is less than $\log 2$ on a sufficiently small ball,
uniformly in the ratio $r_0/\|u_0\|$.

By \eqref{eq:energy}, \eqref{eq:one-trace} and \eqref{eq:slow},
for $n\ge n_0$ we obtain
\begin{align}
 E_n-E_{n+1}&=T\cD(z_n)+O(E_n^{5/2}),\label{eq:en-inc}\\
 E_{n+1}^{-1}-E_n^{-1}
   &=T\cD(z_n/|z_n|)+O(\sqrt{E_n}).\label{eq:reciprocal}
\end{align}
The increments in \eqref{eq:reciprocal} are bounded above and below
by positive constants, by \eqref{eq:coercive}. Since
$E_{n_0}\asymp r_0^2$ and $n_0 r_0^2$ is bounded, summation gives
$E_n\asymp r_0^2/(1+nT r_0^2)$ for $n\ge n_0$.
Before $n_0$, $r_n\le C\|u_n\|$ and
$\|u_n\|\le C(r_n+b^n\|u_0\|)$ yield the remaining bounds in
\eqref{eq:two-sided}. Monotonicity fills the intervals between sample
times. This proves Theorem~\ref{thm:main}.

For each fixed slow trajectory the same argument gives a coefficient
formula. Summing \eqref{eq:reciprocal} and applying \eqref{eq:upper}
gives, for $m=\lfloor t/T\rfloor\to\infty$,
\begin{equation}\label{eq:mean-D}
 \frac1{t E(t)}=
 \frac1m\sum_{n=n_0}^{m-1}\cD(z_n/|z_n|)+O_{u_0}(t^{-1/2}).
\end{equation}
By \eqref{eq:mean-D}, $tE(t)$ has a limit exactly when these averages converge.
In particular its lower and upper limits lie in $[1/D_+,1/D_-]$.

\section{The optimal uniform coefficient}\label{sec:sharp}
The bound \eqref{eq:upper} is uniform over a small ball. To optimize
its leading constant the initial state can vary with the observation
time. We show that this optimization is exactly a finite-dimensional
flow problem with explicitly specified coefficients.

\subsection{Removal of the quadratic rotation}
Let $\Phi_s$ denote the flow of
\begin{equation}\label{eq:cubic-flow}
 \dot a=K_3(a)\quad\text{on } M .
\end{equation}
We first work on a bounded time interval with small initial values.
Since $K_3$ commutes with $R(t)$ and $c(R(t)z)=c(z)$,
Proposition~\ref{prop:rotation} gives the exact identity
\begin{equation}\label{eq:factor}
 Z(s,z)=R\left(s+\tfrac32\int_0^s c(\Phi_v(z))\dd v\right)\Phi_s(z).
\end{equation}
In particular, denoting the argument of $R$ at $s=T$ by $\theta(z)$,
\begin{equation}\label{eq:rotated-map}
 Z(T,z)=R(\theta(z))\Phi_T(z),\qquad
 \Phi_T(z)=z+T K_3(z)+O(|z|^5).
\end{equation}

We will use the energy of the cubic flow itself.
\begin{lemma}\label{lem:radial}
For real $z\in M$,
\begin{equation}\label{eq:radial}
 2\ip z{K_3(z)}=-\cD(z).
\end{equation}
Consequently \eqref{eq:cubic-flow} is forward complete, and for
$s\ge0$, $a\ne0$,
\begin{equation}\label{eq:cubic-bounds}
 \frac1{|a|^{-2}+D_+s}\le |\Phi_s(a)|^2
                   \le\frac1{|a|^{-2}+D_-s}.
\end{equation}
\end{lemma}
\begin{proof}
The change of coordinates also changes the energy.
Write $\|W(z)\|^2=|z|^2+J_3(z)+J_4(z)+O(|z|^5)$ in homogeneous
polynomials. Pairing \eqref{eq:residual} with $2W(z)$ costs
$O(|z|^5)$ in the energy equation. Along \eqref{eq:model},
integration by parts therefore gives
\begin{equation}\label{eq:energy-poly}
 D(\|W\|^2)(z)\,[A_M z+K_2(z)+K_3(z)]
     =-|\tr H_2(z)|^2+O(|z|^5).
\end{equation}
In degree three this gives $DJ_3(z)A_Mz=0$, since
$\ip z{K_2(z)}=0$. Thus $DJ_3(z)K_2(z)=0$ by
\eqref{eq:rotation}. In degree four, average \eqref{eq:energy-poly}
at $R(t)z$ over a full period. The $DJ_4$ term is a total time
derivative, and the inner product with $K_3$ is invariant.
This proves \eqref{eq:radial}. The bounds follow by differentiating
$|\Phi_s(a)|^{-2}$ and using \eqref{eq:coercive}.
\end{proof}

Define
\begin{equation}\label{eq:CL}
 C_L=\sup_{a\in M}|\Phi_1(a)|.
\end{equation}
It is finite and positive, with
$D_+^{-1/2}\le C_L\le D_-^{-1/2}$. Homogeneity gives
\begin{equation}\label{eq:scaling}
 \Phi_s(\alpha a)=\alpha\Phi_{\alpha^2s}(a),\qquad
 \sup_{a\in M}|\Phi_s(a)|=C_L/\sqrt s\quad(s>0).
\end{equation}

\subsection{The image of the cubic flow}\label{sec:image}
We locate the maximum norm on the boundary of the closure of
$\Phi_1(M)$. Let $\mathbb S$ be the unit sphere of $M$ and
$\Psi_\tau$ the flow on
$\mathbb S$ of the tangential vector field
\begin{equation}\label{eq:angular}
 U(\xi)=K_3(\xi)+\tfrac12\cD(\xi)\xi.
\end{equation}
Tangency follows from \eqref{eq:radial}, and compactness gives a
flow for all $\tau\in\R$. Define
\begin{equation}\label{eq:J}
 J(\xi)=\int_{-\infty}^0
   \exp\left(-\int_v^0 \cD(\Psi_\sigma\xi)\dd\sigma\right)\dd v,
 \qquad
 \cK=\{r\xi:\xi\in\mathbb S,\ 0\le r\le\sqrt{J(\xi)}\}.
\end{equation}
Here $1/D_+\le J\le1/D_-$, and truncation at $-A$ has error
at most $\ee^{-D_-A}/D_-$, uniformly in $\xi$.
In particular $J$ is continuous. Equivariance gives $J(R(s)\xi)=J(\xi)$.
Differentiating with respect to the upper endpoint after translating
the integration variables gives
\begin{equation}\label{eq:Jdiff}
 \frac{d}{d\tau}J(\Psi_\tau\xi)=
             1-\cD(\Psi_\tau\xi)J(\Psi_\tau\xi).
\end{equation}

\begin{lemma}\label{lem:image}
The set $\Phi_1(M)$ is the interior of $\cK$ relative to $M$.
On each ray $\{r\xi:r\ge0\}$, $\xi\in\mathbb S$, the radii in
$\Phi_1(M)$ form $[0,\sqrt{J(\xi)})$. No finite input attains
the supremum in \eqref{eq:CL}. The maximum norm on the boundary
of $\cK$ is $C_L$, with
\begin{equation}\label{eq:Jmax}
 C_L^2=\max_{\xi\in\mathbb S}J(\xi).
\end{equation}
For $0<\tau<1$,
\begin{equation}\label{eq:finite-R}
 \sqrt{1-\tau}\,\cK\subset
  \Phi_1\left(\left\{a: |a|\le\sqrt{(1-\tau)/(D_-\tau)}\right\}\right)
  \subset\cK .
\end{equation}
\end{lemma}
\begin{proof}
Write $a(s)=\Phi_s(a_0)$ for $a_0\ne0$, $q=|a|^2$, $\xi=a/|a|$,
and change time by $d\lambda/ds=q$ with $\lambda(0)=0$.
By homogeneity and \eqref{eq:radial},
\begin{equation}\label{eq:timechange}
 \frac{d\xi}{d\lambda}=U(\xi),\qquad
 \frac{dq}{d\lambda}=-\cD(\xi)q,\qquad
 \frac{d(sq)}{d\lambda}=1-\cD(\xi)sq.
\end{equation}
At $s=1$ the value of $q$ is precisely the integral in \eqref{eq:J}
truncated at $-\lambda(1)$ with direction $\xi(1)$. Conversely, to
end with direction $\zeta$ and $\lambda(1)=A>0$, start at
$\xi(0)=\Psi_{-A}\zeta$. In the new time the direction is
independent of $q(0)$, and
\[
 s(A)=q(0)^{-1}\int_0^A
       \exp\left(\int_0^v \cD(\Psi_{w-A}\zeta)\dd w\right)\dd v .
\]
Choosing $q(0)$ equal to the integral gives $s(A)=1$.
As $A$ increases from zero to infinity the truncated integral
in \eqref{eq:J} increases strictly from zero to $J(\zeta)$.
The zero datum supplies the origin. This proves the image description
and \eqref{eq:Jmax}. Finally
$\sqrt{1-\tau}\,\Phi_1(a)=
\Phi_1(\sqrt{1-\tau}\,\Phi_\tau(a))$ by \eqref{eq:scaling}.
By \eqref{eq:cubic-bounds} these rescaled inputs lie in the ball
of \eqref{eq:finite-R}. Its image is compact, so taking closures
proves the inclusion.
\end{proof}

\subsection{The rescaled solution sets of the PDE}\label{sec:set}
We now pass to the original solutions. In addition to convergence
of the optimal norm, we obtain a limit for the whole rescaled image
of each small ball. For bounded nonempty subsets of $H$ let $d_H$
denote the Hausdorff distance, namely the larger of the two suprema
of point-to-set distances.

For the exact states of Section~\ref{sec:slow} we remove the
accumulated time shift, which may be unbounded. Using
\eqref{eq:one-map} and \eqref{eq:rotated-map}, equivariance of
$\Phi_T$ and orthogonality of $R$, we obtain
\begin{equation}\label{eq:a-step}
 \begin{gathered}
  \vartheta_0=0,\qquad \vartheta_{j+1}=\vartheta_j+\theta(z_j),
  \qquad a_j=R(-\vartheta_j)z_j,\\
  a_{j+1}=\Phi_T(a_j)+O(\epsilon(z_j,w_j)).
 \end{gathered}
\end{equation}
The constants are uniform over the initial ball. By
\eqref{eq:upper} and \eqref{eq:tracking},
\begin{equation}\label{eq:asize}
 |a_j|\le C(1+j)^{-1/2},\qquad \|w_j\|\le C(1+j)^{-2}.
\end{equation}

\begin{theorem}\label{thm:envelope}
Under \eqref{eq:test} there is $\kappa>0$ such that for every
fixed sufficiently small
$r>0$ and all sufficiently large $t$,
\begin{equation}\label{eq:hausdorff}
 d_H\left(\{\sqrt t\,u(t):\|u_0\|\le r\},\cK\right)
                  \le C t^{-\kappa}.
\end{equation}
Consequently
\begin{equation}\label{eq:optimal}
 \lim_{t\to\infty}\sqrt t\sup_{\|u_0\|\le r}\|u(t)\|=C_L .
\end{equation}
For every $a\in M$, the data $u_0=W(a/\sqrt{mT})$ give
$\sqrt{mT}\|u(mT)\|\to |\Phi_1(a)|$ as $m\to\infty$.
\end{theorem}
\begin{proof}
The approximation of the rotated states in \eqref{eq:a-step}
can be iterated over a time range whose ratio of endpoints grows
as a small power of the final index.

\paragraph{Step 1. Propagation of the errors.}
Let $0\le j_0<m$ and $D_0\ge0$ with $j_0+D_0\ge1$. Suppose on
$j_0\le j\le m$ that
\begin{equation}\label{eq:dec-comparison}
 |a_j|\le C_0(j+D_0)^{-1/2},\qquad
 \|w_j\|\le C_0(j+D_0)^{-2}.
\end{equation}
The comparison solution $b_j=\Phi_{(j-j_0)T}(a_{j_0})$
obeys the same first bound with a possibly larger constant, by
\eqref{eq:cubic-bounds}. Between $a_j$ and $b_j$ the Lipschitz
constant of $\Phi_T$ is at most $\exp(C_1/(j+D_0))$, since
$DK_3(x)=O(|x|^2)$ and the norm decreases. Iteration of
\eqref{eq:a-step} therefore gives
\begin{equation}\label{eq:propagation}
 |a_m-b_m|\le
 \frac{C}{j_0+D_0}
       \left(\frac{m+D_0}{j_0+D_0}\right)^{C_1}.
\end{equation}
Indeed the errors at step $j$ are $O((j+D_0)^{-2})$ and the sum
of the logarithms of all the amplification factors is at most
$C_1(1+\log((m+D_0)/(j_0+D_0)))$.

\paragraph{Step 2. Approximation from above.}
Take $t=mT+s$, $0\le s<T$, and let $l=\lceil m^{1-\kappa}\rceil$,
where $0<\kappa<1/2$ will be chosen below.
For $j_0=l,D_0=0$, \eqref{eq:dec-comparison} follows from
\eqref{eq:asize}. At time $t$, \eqref{eq:one-state} yields
\begin{equation}\label{eq:terminal}
 \sqrt t\,u(t)=R(s+\vartheta_m)\sqrt{mT}\,a_m+O(m^{-1/2}).
\end{equation}
By \eqref{eq:propagation} and \eqref{eq:scaling},
\[
 \sqrt{mT}\,a_m=\Phi_{1-l/m}(\sqrt{mT}\,a_l)
           +O\big(m^{-1/2+\kappa(1+C_1)}\big).
\]
The main term belongs to $(1-l/m)^{-1/2}\cK$, which is within
$O(m^{-\kappa})$ of $\cK$. Rotations preserve $\cK$.
Figure~\ref{fig:radii} compares this enlargement with the contraction
in \eqref{eq:finite-R} used in Step~3.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,
  setname/.style={anchor=east,inner sep=0pt},
  guide/.style={densely dashed,black!48,line width=.45pt},
  segment/.style={line width=1.1pt},
  stage/.style={font=\sffamily\footnotesize\bfseries,anchor=west,
                text=linkblue,inner sep=0pt}]
  \node[stage] at (-50,8) {Step 2};
  \node[stage] at (-50,-8) {Step 3};
  \node[setname] at (-5,8) {$(1-\tau)^{-1/2}\cK$};
  \node[setname] at (-5,0) {$\Phi_1(M)$};
  \node[setname] at (-5,-8) {$\sqrt{1-\tau}\,\cK$};
  \node at (0,14) {$0$};
  \node at (45,14) {$\sqrt{1-\tau}$};
  \node at (60,14) {$1$};
  \node at (80,14) {$(1-\tau)^{-1/2}$};
  \draw[guide] (45,10.5) -- (45,-8);
  \draw[guide] (60,10.5) -- (60,0);
  \draw[guide] (80,10.5) -- (80,8);
  \foreach \y/\len in {8/80,-8/45}{
    \draw[segment,linkblue] (0,\y) -- (\len,\y);
    \fill[linkblue] (0,\y) circle[radius=.85mm] (\len,\y) circle[radius=.85mm];
  }
  \draw[segment] (0,0) -- (60,0);
  \fill (0,0) circle[radius=.85mm];
  \draw[fill=white,line width=.85pt] (60,0) circle[radius=.95mm];
\end{tikzpicture}
\caption{Cubic comparison sets for $\tau=l/m$ in the radial coordinate
$r/\sqrt{J(\xi)}$, with an open circle at the excluded endpoint.}\label{fig:radii}
\end{figure}

\paragraph{Step 3. Approximation from below and the phase.}
Fix $y\in\cK$. By \eqref{eq:finite-R} with $\tau=l/m$ there
exists $a$ with $|a|\le C\sqrt{m/l}$ such that
$\Phi_1(a)=\sqrt{1-l/m}\,y$. Consider initial data
\[
 u_0(\beta)=W\big(R(\beta)a/\sqrt{mT}\big),\qquad 0\le\beta\le T .
\]
Their norms are $O(l^{-1/2})$, so they lie in the given ball for
all large $m$. We have \eqref{eq:dec-comparison} with $j_0=0$,
$D_0=l$, uniformly in $\beta$ and $y$. Indeed \eqref{eq:upper}
gives the first estimate, and \eqref{eq:tracking} with $w_0=0$
gives $\|w_j\|\le C r_j^4$.
Equations \eqref{eq:terminal} and \eqref{eq:propagation} now yield
\[
 \sqrt t\,u(t;u_0(\beta))
   =\sqrt{1-l/m}\,R(s+\vartheta_m(\beta)+\beta)y
           +O\big(m^{-1/2+\kappa(1+C_1)}\big).
\]
By \eqref{eq:exact-step} and \eqref{eq:a-step}, the real shift
$\vartheta_m(\beta)$ depends continuously on $\beta$ and takes
equal values at $0$ and $T$ since $R(T)=I$.
Thus $s+\vartheta_m(\beta)+\beta$ is a multiple of $T$
for some $\beta$. With $C_1$ enlarged to work in both steps, take
$0<\kappa<1/(2(C_1+2))$. This gives \eqref{eq:hausdorff} and
\eqref{eq:optimal} by \eqref{eq:Jmax}.

For fixed $a$ and $u_0=W(a/\sqrt{mT})$, \eqref{eq:upper} and
\eqref{eq:tracking} give \eqref{eq:dec-comparison} with
$j_0=0$, $D_0=m$. By \eqref{eq:propagation} and \eqref{eq:scaling},
$\sqrt{mT}\,a_m=\Phi_1(a)+O_a(m^{-1/2})$. Now \eqref{eq:terminal}
at $s=0$ and orthogonality give the norm limit.
\end{proof}

\subsection{The leading term on a fixed slow trajectory}\label{sec:individual}
For a fixed slow solution, the recurrence \eqref{eq:a-step} gives
an evolution equation in logarithmic time. For $n\ge1$ put
\begin{equation}\label{eq:logvar}
 v_n=\sqrt{nT}\,a_n,\qquad F(v)=\tfrac12v+K_3(v).
\end{equation}
From \eqref{eq:rotated-map}, \eqref{eq:a-step} and \eqref{eq:asize},
\begin{equation}\label{eq:log-map}
 v_{n+1}=v_n+n^{-1}F(v_n)+O(n^{-3/2}).
\end{equation}
The autonomous reference equation is $v'=F(v)$.
Linear interpolation of the $v_n$ at $s=\log n$ gives a bounded path satisfying
$v'=F(v)+O(\ee^{-s/2})$ almost everywhere, since
$\log(1+1/n)=1/n+O(n^{-2})$ and $F$ is Lipschitz on bounded sets.

\section{Realization of rotating profiles}\label{sec:profiles}
We construct PDE solutions whose scaled amplitudes approach rotating
solutions of $v'=F(v)$, even in the presence of expanding or neutral
directions. Such rotations arise in Section~\ref{sec:onepair} from
equilibria of the scaled energy equations on a single oscillatory
plane with the stationary direction included when present.

\begin{theorem}\label{thm:lift}
Assume \eqref{eq:test}. Let $\mathcal{J}$ be skew-adjoint on the real space $M$ and suppose
$F(\ee^{s\mathcal{J}}x)=\ee^{s\mathcal{J}}F(x)$ for all $s,x$, with $F$ as in
\eqref{eq:logvar}. If $h\ne0$ and $F(h)=\mathcal{J}h$, then there are
arbitrarily small initial states for \eqref{eq:kdv} with
\begin{equation}\label{eq:actual-profile}
 \sqrt t\,u(t)=R(\Theta(t))\ee^{\mathcal{J}\log t}h+o(1)
      \quad\text{in } H
\end{equation}
for some real phase $\Theta(t)$. In particular
$\lim_{t\to\infty}\sqrt t\|u(t)\|=|h|$.
\end{theorem}

\begin{proof}
We prescribe the amplitudes at large integer indices and solve for
small errors in them. The integer $N_0$ below can be taken arbitrarily
large. Index the state at physical time $(n-N_0)T$ by $n\ge N_0$.

\paragraph{Step 1. A recurrence with bounded errors.}
For any trial sequence $x_n$ with $|x_n|\le 2|h|+1$, set
$w_{N_0}=0$, $\vartheta_{N_0}=0$ and construct successively
\[
 z_n=(nT)^{-1/2} R(\vartheta_n)x_n,\qquad
 \vartheta_{n+1}=\vartheta_n+\theta(z_n).
\]
We take $w_{n+1}$ to be the $w$ component of \eqref{eq:exact-step}
at $(z_n,w_n)$. This is the time-$T$ map \eqref{eq:F} in
\eqref{eq:coords}, continuous by Proposition~\ref{prop:wp}.
For large $N_0$ we have $\|w_n\|\le C_h n^{-2}$ throughout.
Indeed \eqref{eq:one-map} gives
$\|w_{n+1}\|\le b\|w_n\|+C_h' n^{-2}$ for some $b<1$
as long as $w_n$ is small, and the bound follows by induction
with $C_h$ sufficiently large.
We apply the $z$ component of \eqref{eq:exact-step}, rotate back by
$R(-\vartheta_{n+1})$ and multiply by $\sqrt{(n+1)T}$.
As in \eqref{eq:log-map}, the condition for consistency is
\begin{equation}\label{eq:consistency}
 x_{n+1}=x_n+n^{-1}F(x_n)+e_n(x_{N_0},\ldots,x_n),
 \qquad |e_n|\le C_h n^{-3/2}.
\end{equation}
Each $e_n$ is continuous in the indicated finite list, by construction.
In particular the estimate holds even for trial sequences that do
not satisfy \eqref{eq:consistency}.

\paragraph{Step 2. A linear estimate independent of the final index.}
Put $x_n=\ee^{\mathcal{J}\log(nT)}(h+y_n)$.
By the equivariance and $F(h)=\mathcal{J}h$, \eqref{eq:consistency} becomes
\begin{align}
 y_{n+1}&=(I+D/n)y_n+f_n(y_{N_0},\ldots,y_n),
          \qquad D=DF(h)-\mathcal{J},\label{eq:y-map}\\
 |f_n|&\le C_h(n^{-1}|y_n|^2+n^{-3/2})\qquad (|y_j|\le1).
 \label{eq:y-error}
\end{align}
Choose $0<\nu<1/2$ so that no eigenvalue of $D$ has real part
$-\nu$. On $N_0\le n\le M_0$ consider the equation with $f_n$
replaced by given vectors $g_n$. On the spectral subspace with
real parts less than $-\nu$ prescribe zero initial value, and on its
invariant complement prescribe zero final value. The unique solution
then satisfies
\begin{equation}\label{eq:green}
 \max_{N_0\le n\le M_0} n^\nu |y_n|
 \le C_D\max_{N_0\le n<M_0} n^{1+\nu}|g_n|.
\end{equation}
To see this, the product $\prod_{j=k}^{n-1}(I+D/j)$ for $n\ge k$
equals $\exp(D\log(n/k)+O_D(1/k))$, with a commuting error,
by the convergent matrix logarithm for $k$ large. On the first
subspace its norm is bounded by $C(n/k)^{-\nu-\epsilon}$
for some $\epsilon>0$, by Jordan form. On the second subspace
the inverse product is bounded by $C(n/k)^{\nu-\epsilon}$.
The forward sum is bounded by a constant times
$n^{-\nu-\epsilon}\sum_{j<n} j^{-1+\epsilon}$ times the right-hand
maximum in \eqref{eq:green}. The backward sum has the corresponding
factor $n^{-\nu+\epsilon}\sum_{j\ge n}j^{-1-\epsilon}$.
These estimates prove \eqref{eq:green}.

\paragraph{Step 3. Passage to an orbit.}
On the finite-dimensional ball $\max_{N_0\le n\le M_0} n^\nu|y_n|\le1$
we evaluate $g_n=f_n$ at the trial sequence and solve the linear
equation. By \eqref{eq:y-error}
and \eqref{eq:green}, the image has weighted norm at most
$C(N_0^{-\nu}+N_0^{\nu-1/2})$. For large $N_0$ this continuous
map has a fixed point by Brouwer's theorem. Take $M_0\to\infty$
and extract a diagonal subsequence in the finite-dimensional coordinates.
Continuity for each fixed prefix gives an infinite solution with
$|y_n|\le n^{-\nu}$. Its reconstructed states obey the exact
time-$T$ map and have initial norm $O(N_0^{-1/2})$.

At time $t=(n-N_0)T+s$, $0\le s<T$, Lemma~\ref{lem:one} gives
$u(t)=R(s)z_n+O(n^{-1})$. Since $t/(nT)\to1$, this proves
\eqref{eq:actual-profile} with $\Theta(t)=s+\vartheta_n$.
\end{proof}

\section{Stationary and oscillating components}\label{sec:actions}
When $0\in\Omega$, the initial value of a spectral observable
determines the limit of the scaled stationary energy $tX(Pu(t))$.
We derive the evolution of this observable for the PDE and then
classify the limiting energies when there is at most one oscillatory
plane.

\subsection{A scalar test at the stationary frequency}
Suppose $L=2\pi n$ for an integer $n\ge1$.
By Zhuo and Liu \cite[\S3, Lemma~3.1]{ZL}, with $a=u/6$ and zero
forcing in their notation, the $n$th Dirichlet eigenvalue
of $-\partial_x^2-u/6$ stays equal to $1/4$ if it starts there.
We fix the spectral parameter at $1/4$. For $u\in H$ define the
normalized endpoint $\ell(u)$ using the solution $f=f[u]$ of
\begin{equation}\label{eq:lax}
 f''+(1/4+u/6)f=0,\qquad f(0)=0,\qquad f'(0)=1,
 \qquad \ell(u)=\frac{2(-1)^n}L f(L).
\end{equation}
Thus $\ell(u)=0$ precisely when $1/4$ is a Dirichlet eigenvalue.
The Volterra equation
\[
 f(x)=2\sin(x/2)-\tfrac13\int_0^x
      \sin((x-s)/2)u(s) f(s)\dd s
\]
gives analytic dependence in $H^2$ near zero, by its Neumann
series first in $C[0,L]$ and then by the differential equation.
In particular $\ell(0)=0$ and
\begin{equation}\label{eq:ell-d}
 D\ell(0)u=\frac2{3L}\int_0^L u(x)(1-\cos x)\dd x=c(Pu).
\end{equation}

\begin{lemma}\label{lem:ell}
Along every sufficiently small energy solution, $t\mapsto\ell(u(t))$
is locally absolutely continuous with
$\frac{d}{dt}\ell(u(t))=\tfrac16\tr u(t)\,\ell(u(t))$ almost everywhere.
In particular,
\begin{equation}\label{eq:ell-exact}
 \ell(u(t))=\ell(u_0)\exp\left(\tfrac16\int_0^t\tr u(s)\dd s\right).
\end{equation}
If $\ell(u_0)=0$ then $\ell(u(t))=0$ for all $t\ge0$.
Only when $\ell(u_0)\ne0$ can we write
$\frac{d}{dt}\log|\ell(u(t))|=\tfrac16\tr u(t)$ almost everywhere.
For the cubic vector field on $M$ we have
\begin{equation}\label{eq:stationary-cubic}
 c(K_3(z))=-\tfrac L{12}c(z)^3 .
\end{equation}
\end{lemma}
\begin{proof}
For $u\in D(A)$ set $a=u/6$. The derivative of $f$ in the direction
$Au+\Bilin(u,u)$ is
\begin{equation}\label{eq:lax-derivative}
 (a'+a'(0)) f-2a f'.
\end{equation}
Indeed the expression and its first derivative vanish at zero,
and applying $\partial_x^2+1/4+a$ to it gives
$(a'''+a'+6aa')f$. At $L$ it equals $a'(0)f(L)$.

For an energy solution use the forward time averages
$u^h(t)=h^{-1}\int_t^{t+h}u(s)\dd s$ on any fixed finite interval.
They belong to $D(A)$ and are continuously differentiable in $H$,
with
\[
 (u^h)_t=Au^h+\Bilin(u^h,u^h)+r_h,\qquad
 r_h=\Bilin(u,u)^h-\Bilin(u^h,u^h)\to0\quad\text{in }L^1 H.
\]
The domain assertion follows by integrating the mild equation,
and convergence by translation continuity and \eqref{eq:bil}.
Also $\tr u^h=(\tr u)^h$ by approximation with smooth linear data
and forcing. Indeed for fixed $h$ the averages of those approximants
converge in the graph norm by the integrated equation.
Apply the chain rule and \eqref{eq:lax-derivative} to $u^h$.
The integral of $D\ell(u^h)r_h$ tends to zero by local boundedness,
and the averaged traces converge in $L^2$. Passing to the limit
in the integral identity gives the asserted differential equation
for the endpoint. Its solution is \eqref{eq:ell-exact} on both branches.

For \eqref{eq:stationary-cubic} apply the differential identity
from \eqref{eq:lax-derivative} to $W(z)$. Put
$\ell(W(z))=c(z)+L_2(z)+L_3(z)+O(|z|^4)$ with homogeneous $L_j$.
By \eqref{eq:residual} and local boundedness of $D\ell$,
\[
 D(\ell\circ W)(z)[A_Mz+K_2(z)+K_3(z)]
       =\tfrac16 c(z)\tr H_2(z)+O(|z|^4).
\]
In degree two, $DL_2(z) A_Mz=0$ since $c(K_2(z))=0$.
Hence $DL_2(z)K_2(z)=0$. In degree three average along $R(t)z$.
The derivative of $L_3$ integrates to zero and Proposition~\ref{prop:rotation}
gives \eqref{eq:stationary-cubic}.
\end{proof}

By \eqref{eq:stationary-cubic}, $X$ satisfies $\dot X=-X^2/9$
under the cubic flow \eqref{eq:cubic-flow}. For the PDE,
$c(Pu)$ is the linearization of $\ell$ at zero by \eqref{eq:ell-d}.
We use the exact endpoint law \eqref{eq:ell-exact} to determine
the limit of $tX(Pu(t))$.
\begin{proposition}\label{prop:X}
For small data, if $0\in\Omega$, then
\begin{equation}\label{eq:Xlimit}
 t X(Pu(t))=X_*+O_{u_0}(t^{-1/2}),\qquad
 X_*=\begin{cases}0&\ell(u_0)=0,\\9&\ell(u_0)\ne0.\end{cases}
\end{equation}
When $0\in\Omega$, every fast trajectory has $\ell(u_0)=0$.
If $0\notin\Omega$ use $X_*=0$ throughout.
\end{proposition}
\begin{proof}
The trace on a fast trajectory is integrable on the half-line by
\eqref{eq:forced}, \eqref{eq:bil} and the exponential bound on
successive periods. Thus \eqref{eq:ell-exact} and convergence to zero
give $\ell(u_0)=0$. On this invariant level, \eqref{eq:ell-d}
and analyticity give $|c(Pu(t))|\le C\|u(t)\|^2$. This quadratic
bound suffices for \eqref{eq:Xlimit} by \eqref{eq:upper}, without
requiring the stationary projection to vanish at finite times.

If $\ell(u_0)\ne0$, then $B_j=3L\ell(u_j)^2/2>0$ for every $j$
by \eqref{eq:ell-exact}.
By \eqref{eq:one-trace}, \eqref{eq:asize}, the mean in
Proposition~\ref{prop:rotation} and
$\ell(u_j)=c(z_j)+O(j^{-1})$, we have
\[
 B_{j+1}=B_j\exp(-T B_j/9+\epsilon_j),\qquad
 B_j=O(j^{-1}),\qquad \epsilon_j=O(j^{-3/2}).
\]
Set $S_j=\sum_{k\ge j}\epsilon_k$ and $A_j=B_j\exp(S_j)$.
Then $A_{j+1}=A_j\exp(-T B_j/9)$, so
$A_{j+1}^{-1}-A_j^{-1}=T/9+O(j^{-1/2})$.
Summation gives $jT B_j=9+O_{u_0}(j^{-1/2})$.
On the intervening interval \eqref{eq:one-state} and
\eqref{eq:asize} give $c(Pu(jT+s))=c(z_j)+O(j^{-1})$.
This proves \eqref{eq:Xlimit}.
\end{proof}

\subsection{Profiles supported on one oscillatory pair}\label{sec:onepair}
For each $p\in\Omega_+$ let $M_p$ be the plane generated by
$\operatorname{Re}\psi_p,\operatorname{Im}\psi_p$, enlarged by
$\R\phi$ if $0\in\Omega$. The only possible frequencies outside
$\{0,\pm p\}$ from a cubic on this subspace are $\pm2p$ and $\pm3p$.
They are absent by \eqref{eq:noharmonic}, independently of the
external theorem. If $0\notin\Omega$ a sum
of three signed copies of $p$ cannot be zero. Thus $M_p$ is invariant
under \eqref{eq:cubic-flow}. The radial identity \eqref{eq:radial}
and Lemma~\ref{lem:ell} give on $M_p$
\begin{equation}\label{eq:XY}
 \dot X=-X^2/9,\qquad
 \dot Y_p=-b_p X Y_p-\delta_p Y_p^2 .
\end{equation}
Here $0<b_p<1/9$ for every $p\in\Omega_+$.

In $v'=F(v)$ the term $v/2$ in \eqref{eq:logvar} contributes
$X$ and $Y_p$ since both energies are quadratic. Thus on $M_p$
the scaled equations in logarithmic time $s$ are
\begin{equation*}\tag{8.7a}\label{eq:scaled-XY}
 X'=X(1-X/9),\qquad Y_p'=Y_p(1-b_pX-\delta_p Y_p).
\end{equation*}
If $0\notin\Omega$, set $X=0$ and omit its equation in
\eqref{eq:XY} and \eqref{eq:scaled-XY}.
The nonzero equilibrium pairs of \eqref{eq:scaled-XY} are
\begin{equation}\label{eq:onepair-values}
 (0,1/\delta_p),\qquad (9,0),\qquad
 \big(9,(1-9b_p)/\delta_p\big),
\end{equation}
where the last two require $0\in\Omega$. For each pair in
\eqref{eq:onepair-values} there are arbitrarily small PDE data for
which $(tX(Pu(t)),tY_p(Pu(t)))$ tends to that pair and
$tY_q(Pu(t))\to0$ for every $q\in\Omega_+\setminus\{p\}$.
Indeed choose $h\in M_p$ with those energies. By
\eqref{eq:stationary-cubic} the stationary component of $F(h)$
vanishes. The oscillatory component is tangent to its circle,
so $F(h)=\sigma A_M h$ for some $\sigma\in\R$. This also holds for
the stationary axis alone, since its image is fixed by $R$.
Theorem~\ref{thm:lift} applies with $\mathcal{J}=\sigma A_M$,
and both rotations in \eqref{eq:actual-profile} preserve the modal
energies. In dimension one the theorem gives the stationary profile
directly. In particular, when both kinds of mode are present,
$X_*=9$ in \eqref{eq:Xlimit} allows both the stationary and the
mixed limits in \eqref{eq:onepair-values}.

\subsection{Individual limits through dimension three}
In these dimensions there is at most one oscillatory plane. Once
the stationary limit is known, a scalar equation suffices to determine
the limiting oscillatory energy.

\begin{theorem}\label{thm:small-dim}
Under \eqref{eq:test}, if $\dim M\le3$ then $\sqrt t\|u(t)\|$
converges for each small solution. On slow trajectories its possible
limits in dimensions one and two are respectively $3$ and
$\delta_p^{-1/2}$. Each is also the uniform coefficient $C_L$ in
its dimension. In dimension three the positive limits are the
square roots of the sums of the coordinates in
\eqref{eq:onepair-values}. All the listed limits occur for
arbitrarily small data.
\end{theorem}
\begin{proof}
Consider a slow trajectory. In dimension one, \eqref{eq:terminal}
and \eqref{eq:Xlimit} give the result since the lower estimate
\eqref{eq:two-sided} excludes zero. Otherwise let $v(s)$ be the
interpolation following \eqref{eq:log-map}. From \eqref{eq:terminal}
and rotation invariance, for $nT\le t<(n+1)T$ we have
\[
 t\|u(t)\|^2=X(v_n)+Y_p(v_n)+O(n^{-1/2}),\qquad
 X(v_n)=X_*+O_{u_0}(n^{-1/2}).
\]
The latter estimate also holds along the interpolation with error
$O_{u_0}(\ee^{-s/2})$ by \eqref{eq:log-map}.
The function $V(s)=Y_p(v(s))$ is bounded and nonnegative.
Since $DY_p$ is bounded along the path, \eqref{eq:scaled-XY} and
the interpolation estimate after \eqref{eq:log-map} give almost everywhere
\[
 V'=V(g-\delta_p V)+O_{u_0}(\ee^{-s/2}),\qquad
 g=1-b_pX_*>0 .
\]
On any closed interval in $(0,g/\delta_p)$ or $(g/\delta_p,\infty)$
the derivative eventually has a strict fixed sign bounded away
from zero while $V$ lies there. Two different limit points would
force crossings in both directions through such an interval between
them. The same derivative bound implies that the limit is a zero of
$V(g-\delta_p V)$, hence either $0$ or $g/\delta_p$.
By \eqref{eq:two-sided} the two limiting energies cannot both vanish
on a slow orbit. Section~\ref{sec:onepair} realizes the resulting
possibilities by Theorem~\ref{thm:lift}.
In dimensions one and two $\cD$ is constant on the unit
sphere by \eqref{eq:D}, so \eqref{eq:J}--\eqref{eq:Jmax} give the
claimed uniform coefficients.
\end{proof}

\subsection{The first mixed length and its uniform coefficient}\label{sec:three}
If $\dim M=3$, write $b=b_p$, $\delta=\delta_p$ for the unique
positive frequency $p$, and set $\eta=9b\in(0,1)$.
By Theorem~\ref{thm:small-dim}, the possible limits of
$\sqrt t\|u(t)\|$ on slow solutions are
\begin{equation}\label{eq:three}
 3,\qquad \delta^{-1/2},\qquad
 \sqrt{9+(1-\eta)/\delta}.
\end{equation}
The optimization over initial data in Theorem~\ref{thm:envelope}
can be reduced to an interval. In fact
\begin{equation}\label{eq:three-opt}
 C_L^2=\max_{0\le q\le1}
 \left(9q+\frac{(1-\eta)q}{\delta[1-(1-q)^{1-\eta}]}\right)
\end{equation}
with value $1/\delta$ at $q=0$ in the expression being maximized.
To see this, set $X(0)=9x$ in \eqref{eq:XY}.
Then $X(t)=9x/(1+xt)$, and for positive $Y=Y_p$,
\[
 Y(1)^{-1}=(1+x)^\eta
       \left(Y(0)^{-1}+\delta\int_0^1(1+xt)^{-\eta}\dd t\right).
\]
Taking the supremum over $Y(0)$ and setting $q=x/(1+x)$ gives
\eqref{eq:three-opt} by continuity. The maximum is at $q=0$
if $2\delta\le b$, and otherwise at the unique interior critical
point. Indeed the second term equals $1/(\delta I(q))$ with
$I(q)=\int_0^1(1-qt)^{-\eta}\dd t$.
Cauchy--Schwarz gives $2I'^2\le 2\eta I I''/(1+\eta)< I I''$
in the interior. The expression is strictly concave, with initial
derivative $9-\eta/(2\delta)$ and final derivative $-\infty$.

At $14\pi$ the equation for the pairs is $k^2+kl+l^2=147$.
For $1\le l\le k$ we have $l\le7$ and $(2k+l)^2=588-3l^2$.
The squares occur at $l=2,7$, giving $(11,2),(7,7)$.
With $(2,11)$ these exhaust the ordered pairs. This is the first
odd dimension greater than one as $L$ increases \mbox{\cite[end of \S2]{ZL}}. Indeed at
$L=2\pi n$ any off-diagonal pair has $k-l=3j>0$ after ordering,
and $(k+l)^2+3j^2=4n^2$, $k+l>3j$. For $n\le6$ one has
$j\le3$, and $(2n-k-l)(2n+k+l)=3j^2$ gives no such pair.
Here $p=120/343$, and the bounds in Section~\ref{sec:finite} give
\begin{equation}\label{eq:147}
 0.01931262<b<0.01931263,\qquad
 0.00001225302<\delta<0.00001225303.
\end{equation}
Thus $C_{14\pi}=\delta^{-1/2}$. The limit $3$ is attained with
$\ell(u_0)\ne0$ and vanishing limiting oscillatory energy.
The other two limits in \eqref{eq:three} occur respectively with
$\ell(u_0)=0$ and $\ell(u_0)\ne0$, the latter with both components
present at leading order.

\section{Direct verification at twelve lengths}\label{sec:finite}
At a specified length one only needs to test the positive
frequencies in \eqref{eq:waves}. We give rational bounds for the
twelve cases in Corollary~\ref{cor:independent}. The calculations
use the boundary problem itself and do not use
Lemma~\ref{lem:phase}. For each $N$,
the pairs are enumerated by testing $4N-3k^2$ for a square
$(k+2l)^2$ with $1\le l\le k\le\lfloor\sqrt N\rfloor$.
For $\sigma=2p$ with $p>0$,
put $t=\rho^3\sigma\in\Z$. In the variable $\xi=x/\rho$ the
vector $(h,-\ii h_\xi,-h_{\xi\xi})^{\mathsf t}$ in \eqref{eq:h}
has endpoint matrix
\[
 E=\exp\left(\tfrac{2\pi\ii}{3}
       \begin{pmatrix}0&1&0\\0&0&1\\-t&3N&0\end{pmatrix}\right).
\]
The first component of this vector at $\xi=0$ is $h(0)=-1$.
Solving for the other two components from the right endpoint
values $h(L)=-\alpha_\sigma$, $h'(L)=0$ yields
\begin{equation}\label{eq:cramer}
 |\Gamma_\sigma|^2=
 \frac{|(E_{11}-\alpha_\sigma)E_{23}-E_{13}E_{21}|^2}
      {3N|E_{12}E_{23}-E_{13}E_{22}|^2}.
\end{equation}

\begin{table}[htbp]
\centering
\caption{Strict lower bounds for the minimum of $|\Gamma_{2p}|^2$
over the $m$ positive frequencies, with $\delta_p$ in place of
$|\Gamma_{2p}|^2$ at $N=11419$.}\label{tab:tests}
\begin{tabular}{rrrr@{\qquad\qquad}rrrr}
\toprule
 $N$ & $m$ & Method & Bound & $N$ & $m$ & Method & Bound\\
\midrule
 7   & 1 & M & $0.97$  & 7203 &2& M & $0.16$\\
 21  & 1 & M & $0.46$  & 11419 &2& M & $0.00016$\\
 91  & 2 & M & $0.058$ & 27979 &3& M & $0.013$\\
 93  & 1 & R & $1.44$  & 40719 &3& R & $0.0011$\\
 147 & 1 & M & $1.90$  & 447811&12& R & $0.014$\\
 273 & 2 & M & $0.052$ &714717675&3& R & $0.10$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Method M. Matrix exponential.}
In the eight M cases we evaluate \eqref{eq:cramer} with outward
rounding to dyadic endpoints of denominator $2^{4096}$. For $\pi$ we use
$16\arctan(1/5)-4\arctan(1/239)$, truncating each alternating
series before its first term of magnitude less than $2^{-4096}$
and enclosing the remainder by that bound. Cube roots of unity
use integer square root bounds for $\sqrt3$.
We divide the exponent matrix by $2^{28}$. Its maximum absolute row
sum is then below $1/2$ for all these arguments. In the exponential
series through degree $500$ we enclose each real and imaginary remainder
by $2^{-500}/501!<2^{-4096}$ and square $28$ times.
All numerator and denominator intervals in \eqref{eq:cramer} are
strictly positive. For the conversion to \eqref{eq:delta} we use
\[
 \sum_j\frac{a_j}{w-q_j}=\frac{\sum_j a_j q_j^2}{w^3-w+p},
 \qquad d_p^2=\frac{4-27p^2}{p^2}.
\]
Indeed the first identity follows by clearing denominators
and using $\sum a_j=\sum a_jq_j=0$. Set $w=0$ and square.
The numerator is a Vandermonde determinant up to sign, so its
square is the discriminant $4-27p^2$.

At $N=11419$ write $p(k,l)=P_{kl}/\rho^3$ as in \eqref{eq:waves}.
Evaluating the right side of \eqref{eq:delta} gives
\[
 0.00016023<\delta_{p(70,53)}<0.00016024,\qquad
 0.00053014<\delta_{p(77,45)}<0.00053015 .
\]
Since $\delta_p=|\Gamma_{2p}|^2d_p^4/(36\cdot72L^2)$ and $d_p\ne0$,
these bounds verify \eqref{eq:test} at this length.
At $N=147$ the same
calculation gives \eqref{eq:147} and encloses the oscillatory
and mixed limits in \eqref{eq:three} within $10^{-12}$ of
$285.678992823588$ and $259.684662933446$, respectively.

\paragraph{Method R. Spatial roots.}
In the four R cases we round outwards to dyadic endpoints
of denominator $2^{4096}$.
Solving \eqref{eq:h} directly gives the bounds in Table~\ref{tab:tests}
for $N=40719$, $447811$ and $714717675$, and a check for $N=93$.
For $t=\rho^3\sigma>0$ we enclose the unique
negative root $r$ of \eqref{eq:cubic} by bisection in
$[-2(1+\lfloor\rho\rfloor),0]$ to width $2^{-300}$.
The other two roots are $(-r\pm\sqrt{12N-3r^2})/2$.
For a root $q$ of \eqref{eq:cubic} the physical wavenumber is
$q/\rho$. We use $\exp(\ii q x/\rho)$ if
$\operatorname{Im}q\ge0$ and $\exp(\ii q(x-L)/\rho)$ otherwise.
This bounds the three basis functions in modulus by one.
With $a(q),b(q)$ the values at $0,L$, respectively, the columns of
the boundary system are $(a(q),b(q),q b(q))^{\mathsf t}$ and the
right side is $(-1,-\alpha_\sigma,0)^{\mathsf t}$.
For the resulting coefficients $w(q)$ we have
$\Gamma_\sigma=(\ii/\rho)\sum_q q\,a(q)w(q)$.
Only in $\exp(\pm2\pi\ii q/3)$ do we reduce $\operatorname{Re}q$
modulo three. The plus sign applies at $L$ for the untranslated
function, the minus sign at $0$ for the translated one.
We retain $\operatorname{Im}q$ and use the full
factor $\ii q/\rho$ for differentiation.
We halve each complex exponent until the sum of absolute real and
imaginary parts is at most $1/2$, use the degree-$80$ Taylor
polynomial with error at most $2^{-80}/81!$, and undo the halvings
by squaring. The interval enclosures of the squared moduli of the
boundary determinants and of $\Gamma_{2p}$ all exclude zero.

At $N=93$ the only pair with $k>l$ is $(7,4)$, with $t=1620$.
For the recorded bound we use the exact roots $r_1=12$ and
$r_{2,3}=-6\pm3\sqrt{19}$. Since $\alpha_\sigma=1$,
\eqref{eq:phases} gives $(x_1,x_2,x_3)=(1,w,w^{-1})$ with
$w=\exp(2\pi\ii r_2/3)$. Substituting \eqref{eq:det-terms}
into \eqref{eq:det} gives
\[
 |\Gamma_{2p}|^2=
 \frac{r_1^2 A_1^2(1-w)^2}
 {3N(A_3-A_2w)(A_2-A_3w)} .
\]
The quotient and the direct solve using bisection give overlapping intervals.

At $N=447811$ distinct positive pairs give the same sum in
\eqref{eq:D}, as their frequency numerators satisfy
$173741632+522756632=230992432+465505832$.
We test all twelve doubles individually as required by \eqref{eq:test}.
The 33 tests in Table~\ref{tab:tests} prove Corollary~\ref{cor:independent}(2).

\appendix
\section{Exclusion of the second and third harmonics}\label{sec:arithmetic}

Nguyen \cite[Lemma~3.3]{Nguyen} states the exclusion of a doubled
frequency for two positive integer pairs. We prove the rational
splitting obstruction used in \eqref{eq:noharmonic}, including
repeated roots and the third harmonic, independently of the
transcendence theorem.

\begin{proposition}\label{prop:cubics}
Let $h\in\{2,3\}$. If $A,B\in\Q$ and both
\begin{equation}\label{eq:cubics}
 X^3-AX+B,\qquad X^3-AX+hB
\end{equation}
split over $\Q$, then $B=0$.
\end{proposition}

The argument is a quadratic Chabauty calculation on a genus-two curve
with two elliptic quotients, in the spirit of \cite{Bianchi}.
Reduction modulo five singles out one neighbourhood of the curve.
There the two elliptic coordinates vary to different orders. We
construct the local height functions needed to detect this difference
directly from multiplication on the elliptic curves.

\subsection{Two maps from the discriminant equation}\label{sec:two-maps}
Suppose that $B\ne0$. By a common rescaling of the roots we may take
both triples integral with no common factor. Write the first as
$a,b,-a-b$, so $A=a^2+ab+b^2$ and $B=ab(a+b)$. For a split cubic
with roots summing to zero the possible residues are as follows.
\begin{equation}\label{eq:five}
\begin{array}{c|ccc}
 A\bmod 5&0,1,4&2&3\\ \hline
 B\bmod 5&0&\pm1&\pm2
\end{array}
\end{equation}
Indeed one can substitute $a,b=0,\ldots,4$.
The same column must allow $hB$, so $B=0\bmod 5$. If also
$A=0\bmod 5$, all six roots would be divisible by five.
Choose $a,b$ to be the two nonzero roots modulo five.
For relatively prime integers $m,n$ with
\[
 m:n=(a-b):(a+b)
\]
we have $5\nmid m$, $5\mid n$ and $n\ne0$.
Since the discriminant $4A^3-27h^2 B^2$ of the second cubic is a square,
there is an integer $Y$ with
\begin{equation}\label{eq:sextic}
 Y^2=D^3-27h^2 n^2(m^2-n^2)^2,\qquad D=m^2+3n^2.
\end{equation}
In fact the right side at $(a-b,a+b)$ equals $16(4A^3-27h^2 B^2)$.
Dividing by a sixth power preserves the square condition.
Also $3\nmid m$. Otherwise $m=3j$ and $3\nmid n$. For $h=2$,
substitution gives $Y^2/81\equiv -n^6\pmod 3$, which is impossible.
For $h=3$ the valuation at three of the right side would be three.

Set $d=h-1$ and $g=h^2-1$. The two curves we use, with their
respective points, are
\begin{equation}\label{eq:maps}
\begin{aligned}
 E_1:\quad y^2&=x^3-3\left(\tfrac{3hd}{2} x-\tfrac{3hd^3}{2}\right)^2,
 & P_1&=\left(\frac {d^2D}{4n^2},\frac {d^3Y}{8n^3}\right),\\
 E_2:\quad y^2&=x^3+\left(\tfrac{3hd}{2}x+\tfrac{hgd^3}{2}\right)^2,
 & P_2&=\left(-\frac{gd^2D}{4m^2},\frac{gd^3Y}{8m^3}\right).
\end{aligned}
\end{equation}
The first identity follows from \eqref{eq:sextic} and the second uses
$D^3=m^2(m^2-9n^2)^2+27 n^2(m^2-n^2)^2$.
We compare $P_1$ with $R_1=(d^2,d^3)$ and $P_2$ with
$R_2=(-gd^2/4,gd^3/8)$.
With $v=v_5$ normalized by $v(5)=1$, let $e=v(n)\ge1$.
Then $v(x(P_1))=-2e$. We choose the sign of $Y$ so that
$Y/m^3\equiv1\pmod{5^{2e}}$, possible by \eqref{eq:sextic}.
Thus $P_2\equiv R_2\pmod{5^{2e}}$ in both affine coordinates.

\subsection{Rank bound by descent}\label{sec:rank}
We need a rational dependence between each $P_i$ and the corresponding
$R_i$. Both curves in \eqref{eq:maps} have Mordell--Weil rank at most
one, as we now verify.

Use Cohen and Pazuki \cite[Definition~1.3 and Proposition~2.2]{CP}
with discriminant parameter $1$. Write $E_2$ as $y^2=x^3+(a_0x+b_0)^2$.
The pairs $(a_0,b_0)$ are $(3,3)$ and $(9,96)$ for $h=2$ and $3$.
In each case $a_0$ is coprime to the cube root of the largest cube
dividing $b_0$. The associated $3$-isogenous curve is $E_1$ since
$\widehat b_0=(27b_0-4a_0^3)/9$ is $-3$ and $-36$, respectively.
For their common rank $r$ the descent formula is
\[
 3^{r+1}=|\operatorname{im}\alpha_2|\,|\operatorname{im}\alpha_1|.
\]
Here $\alpha_2$ is the class of $y-(a_0x+b_0)$ modulo rational cubes,
and $\alpha_1$ is the class of $y-\sqrt{-3}(a_0x+\widehat b_0)$
modulo cubes of $K=\Q(\sqrt{-3})$. The identity at infinity maps
to $1$ on each curve. The exceptional value $\alpha_2(0,b_0)$
is the class of $1/(2b_0)$.

For a prime $\ell>3$ a negative valuation of $x$ is even, and the
valuation of $y$ is then $3v_\ell(x)/2$. The $y$ term has strictly
smaller valuation than the other term in each descent map.
For integral coordinates at $\ell$ with $x\ne0$, the two factors of $x^3$
obtained by changing the minus sign to a plus cannot both vanish
at a prime over $\ell$. Otherwise $x$ and the nonzero constant $b_0$ or $\widehat b_0$
would vanish there.
Hence the valuations of either descent class at these primes are
zero modulo three. In particular $|\operatorname{im}\alpha_2|\le9$.

For an affine point of $E_1$ the representative of $\alpha_1$
satisfies
$\operatorname{N}_{K/\Q}(y-\sqrt{-3}(a_0x+\widehat b_0))=x^3$.
Since $2$ is inert
and $3$ ramifies in $K$, the valuations above $2,3$ are also
multiples of three. The Eisenstein integers are Euclidean, so the
class can be represented by a unit. To distinguish the units modulo
cubes, reduce at $2$ after removing the power of $2$ in the
representative. For $v_2(x)<0$ the unit part reduces to $1$
by dominance of the rational $y$ term. For $v_2(x)=0$ the
representative is a unit with integral coefficients in the basis
$1,\sqrt{-3}$. It therefore reduces to $1$ since $\sqrt{-3}$
reduces to $1$ in $\mathbb F_4$.
For $h=2$ an even integral $x$ at two would give
$y^2\equiv5\pmod8$. For $h=3$ the analogous obstructions are
\[
 v_2(x)=1\ \Longrightarrow\ y^2/4\equiv3,7\pmod8,\qquad
 v_2(x)\ge3\ \Longrightarrow\ y^2/16\equiv5\pmod8 .
\]
In the remaining case $x=4w$ with $w$ odd,
division of the representative by $8$ gives
$y/8-9\sqrt{-3}(w-1)/2$. Both coefficients are integral at two
by the equation of $E_1$ and the norm is odd, giving reduction $1$.
The three unit classes reduce
to the three different elements of $\mathbb F_4^\times$.
Thus $\alpha_1$ is trivial and $r\le1$.

\subsection{A height comparison on rational points}\label{sec:height}
The rank bound allows us to compare multiples of $P_i$ and $R_i$
once we know that $R_i$ has infinite order. We construct a height
whose values on their lifts satisfy \eqref{eq:height-multiple}.
The comparison with the elliptic logarithm in
\eqref{eq:proportional} will then give the valuations
\eqref{eq:incompatible} needed for the contradiction.

For either curve $E$ write
$y^2=f(x)=x^3+a x^2+b x+c$. Use homogeneous coordinates $W=(X,Z)$
for the $x$-coordinate, with $(1,0)$ at the identity $O$.
Let $M_k$ be the relatively prime homogeneous polynomial pair for
$x([k]P)$ of degree $k^2$, normalized by $M_k(1,0)=(1,0)$, for
$k\ge1$. We use the division polynomial formulas
\cite[Theorem~5.21, Lemmas~5.22 and~5.24, Corollary~5.23]{Suth}.
They apply after the integral translation to the short equation
($3\mid a$ here).
Normalization and coprimality give $M_j\circ M_k=M_{jk}$.
The duplication formula is
\begin{equation}\label{eq:dup}
 M_2(W)=\big(X^4-2bX^2 Z^2-8cXZ^3+(b^2-4ac)Z^4,\,
                  4Z(X^3+aX^2Z+bXZ^2+cZ^3)\big).
\end{equation}
Write $M_k(1,u)=(d_k(u),s_k(u))$. We have
\begin{equation}\label{eq:mk}
 d_k(u)=1+O(u^2),\qquad s_k(u)=k^2u+O(u^2)
\end{equation}
with integral coefficients at five. For the short equation
$y^2=x^3+Ax+B$ the first numerator is monic of degree $k^2$
and has no term of degree $k^2-1$. Indeed the division polynomials
are weighted homogeneous with weights $1,2,3$ on $x,A,B$,
respectively, after squaring the denominator and eliminating $y^2$.
There is no coefficient of weight one. Under $x\mapsto x+c_0$,
translation of the input contributes $k^2 c_0 u$ to the first
coordinate and translation back subtracts the same term.

\paragraph{The factor at five.}
Let $\log_5$ be the $5$-adic logarithm with $\log_5 5=0$.
Write $[W]_1=X$. For $u\in25\Z_5$ define
\begin{equation}\label{eq:lambda0}
 \lambda_0(X,Z)=
 \lim_{j\to\infty}25^{-j}\log_5 [M_{5^j}(X,Z)]_1,
 \qquad X\ne0,\quad u=Z/X.
\end{equation}
To prove convergence, set $G=s_5/d_5$ and $u_j=G^{\circ j}(u)$.
By \eqref{eq:mk},
\[
 v(u_j)\ge 2+2j,\qquad
 v(u_j-\widetilde u_j)\ge v(u-\widetilde u)+2j.
\]
The limit equals
\begin{equation}\label{eq:locseries}
  \log_5 X+\sum_{j\ge0}25^{-j-1}\log_5 d_5(u_j).
\end{equation}
For $\tau_j(u)=25^{-j-1}\log_5 d_5(u_j)$ the absence of a linear
term in $d_5$ gives
\[
 v(\tau_j(u))\ge 2+2j,\qquad
 v(\tau_j(u)-\tau_j(\widetilde u))\ge v(u-\widetilde u)+2j.
\]
Thus the series converges and its sum is $1$-Lipschitz on $25\Z_5$.
Moreover
\begin{equation}\label{eq:localmultiple}
 \lambda_0(M_k W)=k^2\lambda_0(W).
\end{equation}
In fact $M_k$ preserves this domain and commutes with $M_{5^j}$.
The extra term $25^{-j}\log_5 d_k(u_j)$ tends to zero.

On the larger domain where $M_9 W$ belongs to the domain of
\eqref{eq:lambda0}, set
\[
 \lambda(W)=81^{-1}\lambda_0(M_9 W).
\]
This agrees with $\lambda_0$ on its domain and satisfies
\begin{equation}\label{eq:lambda-properties}
 \lambda(M_k W)=k^2\lambda(W),\qquad
 \lambda(qW)=\lambda(W)+\log_5 q\qquad(q\in\Q_5^\times).
\end{equation}
If the inputs are integral at five and the first coordinates of
their $M_9$ images are units, congruences of inputs modulo $5^j$,
$j\ge1$, are preserved by $\lambda$ on this domain.
This follows from the polynomial formula for $M_9$,
\eqref{eq:locseries} and the Lipschitz bound.

\paragraph{The other factors.}
For $W\in\Q^2\setminus\{0\}$ and a prime $\ell\ne5$ let
$\nu_\ell(W)=\min(v_\ell(X),v_\ell(Z))$. Define the real limit
\begin{equation}\label{eq:mu}
 \mu_\ell(W)=\lim_{j\to\infty}4^{-j}\nu_\ell(M_{2^j}W).
\end{equation}
For fixed $k$, the difference
$\nu_\ell(M_k W)-k^2\nu_\ell(W)$ is bounded. By homogeneity
it suffices to use primitive $\ell$-adic pairs, a compact set
on which the coordinates of $M_k$ never vanish simultaneously.
The bound for $k=2$ gives convergence by a geometric series.
The bound for any $k$ and commutation give
\begin{equation}\label{eq:mu-properties}
 \mu_\ell(M_k W)=k^2\mu_\ell(W),\qquad
 \mu_\ell(qW)=\mu_\ell(W)+v_\ell(q).
\end{equation}
Only $2$ and $3$ divide the discriminants of the two equations.
At all other primes of \eqref{eq:mu}, duplication preserves
primitive pairs. This also follows from \eqref{eq:dup}, since
at a root of $f$ the first coordinate in the chart $Z=1$ is $f'(X)^2$.

The following table lists lifts of $P_1,P_2,R_1,R_2$,
respectively. We choose a common scaling for $U,V$ such that at
$n=0,m=1$ the first becomes $(1,0)$ and the second becomes $V_*$.
\begin{equation}\label{eq:lifts}
\begin{array}{c|cccc}
 h & U & V & U_* & V_* \\ \hline
 2 & (D,4n^2)&(-3D,4m^2)&(1,1)&(-3,4)\\
 3 & (D,n^2)&(-8D,m^2)&(4,1)&(-8,1)
\end{array}
\end{equation}
For these four lifts the limits are rational and vanish away
from two and three. We claim that
\begin{equation}\label{eq:mu-table}
\begin{array}{cc|cccc}
 h& &U&V&U_*&V_*\\ \hline
 2&\mu_2&s&s&0&0\\
 2&\mu_3&0&2/3&0&2/3\\
 3&\mu_2\ (2\mid n)&0&26/9&8/3&26/9\\
 3&\mu_2\ (2\nmid n)&8/3&38/9&8/3&26/9\\
 3&\mu_3&0&0&0&0
\end{array}
\quad
s=\begin{cases}2& m,n\text{ both odd},\\0&\text{otherwise}.\end{cases}
\end{equation}

Indeed $b^2-4ac=0$ on all four curves, so a unit first coordinate
stays a unit under duplication at $2$ and $3$. At three,
$D$ is a unit. The only exceptional lifts are $V,V_*$ for $h=2$.
On this $E_2$, if $v_3(X)=1$ and $v_3(Z)=0$, the two coordinates in
\eqref{eq:dup} have valuations $3$ and $2$ respectively.
After division by $9$ the same pattern recurs, giving
$\sum_{j\ge1}2\cdot 4^{-j}=2/3$.
At two when $h=2$ and $m,n$ are odd, $D\equiv4\pmod8$
and we first divide both pairs by $4$. This gives the row for $s$.

For $h=3$ each triple has two odd roots and one even root.
Indeed a triple with all roots even would give $4\mid A$, hence
all the roots in the other triple would also be even.
The even root is divisible by four. Indeed, writing $s,t$ for the
two odd roots in either triple gives $A=s^2+st+t^2$.
An even root congruent to $2\bmod 4$
would give $A\equiv3\pmod 4$ in both triples, and substitution
modulo $16$ gives
\[
\begin{array}{c|cccc}
 A\bmod 16&3&7&11&15\\ \hline
 B\bmod 16&\pm2&\pm6&\pm6&\pm2
\end{array}
\]
with no column containing both $B$ and $3B$.
Consequently, if the two roots selected modulo five are odd,
then $m$ is odd and $n$ even. Otherwise $m,n$ are odd and
$m^2\equiv n^2\pmod{16}$.

For the remaining entries of \eqref{eq:mu-table} write $X/Z=2^i w$
with $Z,w$ units at two. With $(X',Z')=M_2(X,Z)$ the following
transitions follow by substitution into \eqref{eq:dup}.
The last column is $2^{-i'}X'/Z'\bmod 4$ with
$i'=v_2(X')-v_2(Z')$.
\begin{equation}\label{eq:dup-table}
\begin{array}{c|cc|cc|c}
 &i&w\bmod4&v_2(X')&v_2(Z')&w'\bmod4\\ \hline
 E_1&2&1&10&8&1\\
 E_2&3&1,3&12&8&3\\
 E_2&4&1,3&15&10&3\\
 E_2&5&3&17&14&3
\end{array}
\end{equation}
For example, in the first row set $w=1+4j$, $Z=1$.
After division by $2^{10}$ and $2^8$ the two coordinates are
both $1\bmod 4$. For $E_2$ substitute $w=1+2j$ in the first
two rows for that curve and $w=-1+4j$ in the last.
If $n$ is odd then $D/(4n^2)\equiv D/(4m^2)\equiv1\pmod4$,
so $U,V$ start at $i=2,5$ respectively.
If $n$ is even then $D$ is odd and $V$ starts at $i=3$.
The row for $E_1$ gives $8/3$, and the cycle $3,4,5$ for $E_2$
gives $(8\cdot16+10\cdot4+14)/63=26/9$ starting at $3$
and $(14\cdot16+8\cdot4+10)/63=38/9$ starting at $5$.

\paragraph{Comparison of multiples.}
For these lifts, whenever $\lambda$ is defined, put
\begin{equation}\label{eq:height}
 H(W)=\lambda(W)-\sum_{\ell\ne5}\mu_\ell(W)\log_5\ell.
\end{equation}
Only the rational values in \eqref{eq:mu-table} will be used.
If two such lifts $W,W_*$ with $\lambda$ defined represent points
$P,R$ on the same curve and $[k]P=[j]R$ for nonzero integers $k,j$, then
\begin{equation}\label{eq:height-multiple}
 k^2 H(W)=j^2 H(W_*).
\end{equation}
Indeed $M_{|k|}W=q M_{|j|}W_*$ for some nonzero rational $q$.
By \eqref{eq:lambda-properties} and \eqref{eq:mu-properties}
the difference in \eqref{eq:height-multiple} is
$\log_5 q-\sum_{\ell\ne5}v_\ell(q)\log_5\ell=0$.

\subsection{The comparison modulo powers of five}\label{sec:comparison}
We finish the proof of Proposition~\ref{prop:cubics} by evaluating
\eqref{eq:height-multiple} at the points \eqref{eq:maps}.
To evaluate the two reference lifts write
$F=X^3+aX^2Z+bXZ^2+cZ^3$, $F_X=\partial_X F$ and
$J=4F(3X+aZ)-F_X^2$.
The chord through a point and its double gives
\[
 M_3 W=(XJ^2-8FF_XJ+64F^3,\,ZJ^2).
\]
Two applications give the following residues modulo $125$.
\begin{equation}\label{eq:refs}
\begin{array}{c|cc|cc}
 h&M_3 U_*&M_3 V_*& M_9 U_*& M_9 V_* \\ \hline
 2&(109,25)&(45,89)&(14,100)&(14,25)\\
 3&(56,100)&(60,31)&(21,25)&(104,25)
\end{array}
\end{equation}
In particular both $\lambda$ values exist. By \eqref{eq:locseries}
and $\log_5 x\equiv(x^4-1)/4\pmod{25}$ for units,
$\lambda(U_*)\equiv\lambda(V_*)$ equals $10$ for $h=2$ and $20$
for $h=3$ modulo $25$. Since $\log_5 2\equiv10$ and
$\log_5 3\equiv20$, \eqref{eq:mu-table} gives in both cases
\begin{equation}\label{eq:refvalues}
 H(U_*)\equiv 10\pmod{25},\qquad H(V_*)\equiv5\pmod{25}.
\end{equation}

For clarity, the elliptic logarithm used here is the formal logarithm
at $O$ applied after multiplication by $9$ and divided by $9$.
We denote it by $\mathcal L$ on either curve. Both equations have good
reduction at five and both reduced groups have nine elements by direct
counting. By \cite[VII, Proposition~2.2 and IV, Theorem~6.4]{Silverman},
on the kernel of reduction the logarithm is a homomorphism preserving
the valuation of the parameter $-x/y$.
Indeed the formal logarithm is an isomorphism on each
$5^j\Z_5$, $j\ge1$. Thus $v(\mathcal L(P))=-v(x(P))/2$
when $v(x(P))<0$. By \eqref{eq:refs} both $\mathcal L(R_i)$
have valuation one, so the $R_i$ have infinite order.
Thus $E_i(\Q)$ has rank one by Section~\ref{sec:rank}.
For each $P\in E_i(\Q)$ there are integers $k\ne0$ and $j$ with
$[k]P=[j]R_i$, by clearing denominators and torsion.
Then $k\mathcal L(P)=j\mathcal L(R_i)$, so $j\ne0$ whenever
$\mathcal L(P)\ne0$. Take $P=P_i$ with $(W,W_*)=(U,U_*)$ or
$(V,V_*)$, respectively. If $\mathcal L(P)\ne0$ and $\lambda$ is
defined on both lifts, we can use \eqref{eq:height-multiple} and
eliminate $j/k$ to obtain
\begin{equation}\label{eq:proportional}
 H(W)=H(W_*)\left(\frac{\mathcal L(P)}{\mathcal L(R_i)}\right)^2.
\end{equation}

Now $v(\mathcal L(P_1))=e$ and
$v(\mathcal L(P_2)-\mathcal L(R_2))\ge2e$.
For the latter inequality, $P_2$ and $R_2$ agree modulo $5^{2e}$
on the smooth model. Equivalently the chord for $P_2-R_2$ has
unit numerator and denominator divisible by $5^{2e}$ in its slope.
All the heights are defined, since
\[
 m^{-2}U\equiv(1,0),\qquad m^{-2}V\equiv V_*\pmod{5^{2e}},
\]
and $M_9$ preserves these congruences.
It follows from \eqref{eq:refvalues} and \eqref{eq:proportional} that
\begin{equation}\label{eq:incompatible}
 v(H(U))=2e-1,\qquad v(H(V)-H(V_*))\ge2e.
\end{equation}
The congruences for the inputs and the Lipschitz bound for $\lambda$
give
\[
 \lambda(U)-\lambda(V)+\lambda(V_*)\equiv
 \lambda(1,0)=0\pmod{5^{2e}},
\]
since the common scaling cancels. By \eqref{eq:mu-table} the same
congruence holds for $H$ unless $h=3$ and $n$ is odd. This contradicts
\eqref{eq:incompatible} in all but that case. In the exceptional case
the correction at two gives
\[
 H(U)\equiv-\left(\tfrac83-\tfrac{38}9+\tfrac{26}9\right)\log_5 2
         =-\tfrac43\log_5 2\pmod{25}.
\]
Hence $H(U)/H(U_*)\equiv2\pmod5$, impossible for the square in
\eqref{eq:proportional}. This proves
Proposition~\ref{prop:cubics}.\qed

\section{Infinite families without the transcendence input}\label{sec:bases}
For each sequence in Corollary~\ref{cor:independent}(3) we choose
a base length at which selected real roots of the doubled cubics
are rationally independent together with $1$. We select two roots
from each real triple and the single real root from every other
triple. Suitable prime multiples preserve the undamped frequencies
while varying the endpoint phases, so that \eqref{eq:test} holds
simultaneously at all positive frequencies.

\subsection{Representations of \texorpdfstring{$p^n$ and $3p^n$}{p\string^n and 3p\string^n}}
Let $\omega=\exp(\ii\pi/3)$. In the Euclidean ring $\Z[\omega]$
the norm of $k+l\omega$ is $k^2+kl+l^2$ and
\begin{equation}\label{eq:real-cube}
 2\operatorname{Re}\big[(k+l\omega)^3\big]=(2k+l)(k-l)(k+2l).
\end{equation}
For a prime $p\equiv1\bmod 3$ choose $\alpha=a+b\omega$ of
norm $p$, with argument $\theta$ in $(0,\pi/3)$. Indeed
$X^2-X+1$ has two distinct roots modulo $p$, so $p$ splits
as the product of two nonassociate conjugate primes.
The prime $3$ is ramified with factor $1+\omega$ of norm $3$.

Choose $N=e p^n$ with
\begin{equation}\label{eq:bases}
 (e,n)=(1,2m-1),\quad(3,2m-1),\quad(3,2m)
\end{equation}
for $m\ge1$. These choices give lengths in $\cN^2$, the
even-dimensional part of $\cN^3$ and the mixed part of $\cN^3$,
respectively. In the order of \eqref{eq:bases} the dimensions are
$2m,2m,2m+1$, as in Corollary~\ref{cor:independent}(3).
Let $\beta=1$ when $e=1$ and $\beta=1+\omega$ when $e=3$.
Up to multiplication by a unit and conjugation, all elements
of norm $N$ are
\begin{equation}\label{eq:factorization}
 z_j=\beta\alpha^{(n+j)/2}\ol\alpha^{(n-j)/2},\qquad
 j=n,n-2,\ldots\ge0 .
\end{equation}
For $j>0$ a point and its conjugate are nonassociate by unique
factorization. Thus neither lies on a sector edge or diagonal,
since on such a line a point is associate to its conjugate.
Each gives one representative with argument strictly between
$0$ and $\pi/3$ after multiplication by a unit. These correspond
to one pair and its reverse. The index $j=0$ occurs only in
the last case and gives the diagonal pair. This proves the
dimension and class claims.

The signed numerators of the nonzero frequencies are
$\pm 2\operatorname{Re}(z_j^3)$. Divided by $2N^{3/2}$ these
are, up to sign, $\cos(3j\theta)$ if $e=1$ and
$\sin(3j\theta)$ if $e=3$.
We choose the prime so that the cubics
\begin{equation}\label{eq:desired-cubics}
 R^3-3NR+t,\qquad t=2\rho^3 p_i,\quad p_i\in\Omega_+,
\end{equation}
are irreducible over $\Q$ with nonsquare discriminants in pairwise
different square classes. Taking either sign of a numerator merely
negates the roots.

\subsection{Irreducibility and discriminant square classes before specialization}
To vary the split prime, treat $\xi=a/b$ as an indeterminate,
replacing $\alpha$ by $\xi+\omega$ in \eqref{eq:factorization}.
This divides $N$ by $b^{2n}$ and each numerator by $b^{3n}$.
It amounts to scaling the roots in \eqref{eq:desired-cubics} by
$b^{-n}$ and does not change any square class after specialization.
All these coefficients are in $\Q(\xi)$, since
$2\operatorname{Re}(z_j^3)$ is the sum of the conjugate expressions.

We pass to $\C(w)$ by setting $w^2=(\xi+\omega)/(\xi+\ol\omega)$.
This field contains $\xi$ and the square root
$\sqrt{\xi^2+\xi+1}=w(\xi+\ol\omega)$.
In this field the normalized trigonometric expressions are
Laurent polynomials with $w$ in place of $\exp(\ii\theta)$.
For the rescaled cubics in \eqref{eq:desired-cubics} put
\[
 N'=N/b^{2n}=e(\xi^2+\xi+1)^n,\qquad
 t'=t/b^{3n},\qquad R=\sqrt{N'}\,X .
\]
Dividing $R^3-3N'R+t'$ by $(N')^{3/2}$ gives the polynomial
\begin{equation}\label{eq:laurent}
 X^3-3X+F(w).
\end{equation}
Here $F(w)=t'/(N')^{3/2}$. For $e=1$ all $j$ are odd, so
replacing $w$ by $\ii w$ changes
all cosines to sines up to signs. Thus the list of $F$, up to sign,
is
\[
 F_k(w)=2(w^k-w^{-k})/\ii,\qquad k=3j,\quad j>0 .
\]
The change of variable is common to the whole list.

\begin{lemma}\label{lem:laurent}
The cubics \eqref{eq:laurent} are irreducible over $\C(w)$.
The elements $F^2-4$ are nonsquares, with different square classes
for distinct $F$ up to sign.
\end{lemma}
\begin{proof}
A rational root $R$ must be a Laurent polynomial by integrality.
Its highest and lowest exponents are $k/3$ and $-k/3$.
Write its leading coefficient as $c$ and set
$R_0=c w^{k/3}+c^{-1}w^{-k/3}$. Then
$R_0^3-3R_0=c^3 w^k+c^{-3}w^{-k}$.
The leading term agrees with that of $-F_k$, but the other
term cannot agree since the product of the outer coefficients
of $F_k$ is four. Thus $R\ne R_0$, and
\[
 (R-R_0)(R^2+RR_0+R_0^2-3)=-F_k-(R_0^3-3R_0)
\]
is impossible. The left side has highest exponent at least $k/3$
since the second factor has leading term $3c^2w^{2k/3}$. The
right side has highest exponent $-k$.

For the square classes, observe that
\[
 F_k^2-4=-4w^{-2k}(w^{4k}-w^{2k}+1).
\]
Each of the two distinct nonzero roots of $y^2-y+1$ has $2k$
simple preimages under $y=w^{2k}$. The only poles are at zero
and infinity, both of order $2k$. Thus $F_k^2-4$ has odd order
at exactly $4k$ points of the projective line. Multiplication
by a square in $\C(w)^\times$ preserves the set of such points.
Since $4k>0$ and the counts differ for distinct $k$, these elements
are nonsquares in pairwise distinct square classes.
\end{proof}

\subsection{Specialization at split primes}
The discriminant of \eqref{eq:laurent} is $-27(F^2-4)$.
By Lemma~\ref{lem:laurent} the original cubic polynomials over
$\Q(\xi)$ and the quadratic equations obtained by adjoining
a square root of any discriminant or product of two distinct
discriminants are irreducible even over $\C(\xi)$.
Indeed a factorization would persist in $\C(w)$.

For a reduced fraction put $\operatorname{ht}(a/b)=\max(|a|,|b|)$.
Fix an absolutely irreducible curve over $\Q$ with a map to
$\mathbb P^1$ over $\Q$ of degree at least two. By
\cite[Proposition~3.4.2]{Serre}, its rational points have only
$O(H)$ distinct images of height at most $H$. We apply this bound
to the finite list of cubic and quadratic covers just obtained. We may discard
the finitely many branch values, poles and singular images.
Since a reducible cubic has a rational root, there are only
$O(H)$ exceptional values to height $H$. By the prime number
theorem in arithmetic progressions there are
$\gg H^2/\log H$ primes $p\le H^2$ congruent to one modulo three.
Each provides coprime positive $a,b\le H$, and different primes
give different reduced fractions. Thus for infinitely many bases
the cubics \eqref{eq:desired-cubics} are irreducible over $\Q$
and their discriminants are nonsquares in pairwise distinct square classes.

For any such base, the rational spans of the three roots for the
different cubics in \eqref{eq:desired-cubics}, together with
$\Q$ itself, form a direct sum. To see this, use the Galois group
of the compositum of the splitting fields. On each triple it
induces $S_3$ by irreducibility and the nonsquare discriminant.
The map from the rational permutation representation to the
span of the roots annihilates the constants and is nonzero.
On the sum-zero plane it is injective since this plane is
irreducible under $S_3$. The determinant on that plane is the
sign character, corresponding to the square root of the
discriminant. These characters are distinct because the square
classes are distinct. Thus the planes and the trivial representation
are pairwise nonisomorphic irreducibles and their sum is direct,
by complete reducibility in characteristic zero.
In particular one may take two roots from every real triple and
the single real root from every other triple to obtain a list
$r_1,\ldots,r_d$ such that $1,r_1,\ldots,r_d$ are rationally
linearly independent.

\subsection{From real phases to the interaction coefficients}
Fix one such base $N$ and put $\rho_\circ=\sqrt{3N}$,
$L_\circ=2\pi\rho_\circ/3$. Let $q$ tend to infinity through primes congruent to two modulo
three. Such primes are inert in $\Z[\omega]$, so every element
of norm $q^2 N$ is divisible by $q$. Thus the positive pairs
are exactly the old pairs multiplied by $q$, with $\rho$ multiplied
by $q$ and every frequency unchanged. In \eqref{eq:desired-cubics}
the roots are multiplied by $q$ and the integer $t$ by $q^3$.
Consequently the endpoint parameter $\alpha_\sigma$ at the new
length is constant along this progression of primes.

For the selected roots $\mathbf r=(r_1,\ldots,r_d)$ the phases
$\exp(2\pi\ii q r_j/3)$ are jointly equidistributed
on the $d$-torus. Indeed we use Vinogradov's theorem in the form
\[
 \sum_{\substack{p\le X\\p\ \mathrm{prime}}}
          \exp(2\pi\ii p\theta)=o(X/\log X)
             \qquad(\theta\in\R\setminus\Q)
\]
recorded in \cite[\S2, following (5)]{ST}.
For a nonzero integer vector $h$, the three numbers
$(h\cdot\mathbf r+b)/3$, $b=0,1,2$, are irrational.
Expanding the indicator of the desired residue class into the
three additive characters and applying this theorem gives the
claim by Weyl's criterion and the prime number theorem modulo
three.

We use the phases and sums in \eqref{eq:phases}--\eqref{eq:det-terms}
and the identity \eqref{eq:det}, all established before the use
of Lemma~\ref{lem:phase} in Proposition~\ref{prop:det}.
For a real triple the two selected phases determine the third
because $x_1x_2x_3=1$. Thus the normalized phases $x_j$ can
approach any triple of modulus one with product one.
The scaling of the roots cancels against that of $\rho$ in
$\Gamma_\sigma$. Take the target phases to be
$(\exp(\ii\theta),1,\exp(-\ii\theta))$.
In \eqref{eq:det-terms}, $D_-^{\,\circ}$ has a simple zero at
$\theta=0$, since $A_1-A_3=-3r_2\ne0$ in the
local numbering of the triple. The numerator $B^\circ$ has
a double zero with quadratic coefficient $r_2 A_2\ne0$.
Continuity for small $\theta\ne0$ thus permits any sufficiently
small strictly positive value of $|\Gamma_\sigma|^2$ as a limit.

For a cubic with a single real root $r_j$ at the base, divide the
three base roots by $\rho_\circ$ to obtain the physical wavenumbers
$r,w,\ol w$, where $r=r_j/\rho_\circ$ and $\operatorname{Im}w>0$.
They are independent of $q$. Put $l=qL_\circ$ and expand
$h_\sigma$ in the basis
\[
 \ee^{\ii r x},\qquad \ee^{\ii w x},\qquad
 \ee^{\ii\ol w(x-l)}
\]
with coefficients $A,B,C$. Here
$E=\ee^{\ii r l}=\exp(2\pi\ii q r_j/3)$. Omitting
terms with exponentially small multipliers gives the equations
\[
 A+B=-1,\qquad AE+C=-\alpha_\sigma,\qquad
 rAE+\ol w C=0 .
\]
The inverse matrix is bounded uniformly for $|E|=1$ since
$r-\ol w\ne0$, so restoring the omitted terms changes the
coefficients by $O(\exp(-c q))$ for some $c>0$. Substitution
of $AE=\ol w\alpha_\sigma/(r-\ol w)$ into the derivative gives
\[
 \Gamma_\sigma=\ii w
   \left(\frac{(r-w)\ol w}{(r-\ol w)w}\,
        \alpha_\sigma\exp(-\ii r q L_\circ)-1\right)
                 +O(\exp(-c q)).
\]
The coefficient of the variable phase has modulus one inside
the parentheses. The limiting squared modulus thus ranges over
$[0,4|w|^2]$.

For each double choose admissible target phases giving a strictly
positive limiting squared modulus. Joint equidistribution supplies
a single increasing sequence of inert primes along which the selected
phases approach their targets. After discarding a finite prefix,
every length $qL_\circ$ in this sequence satisfies \eqref{eq:test}
with the same frequency set as its base. Applying the construction
separately to the three choices in \eqref{eq:bases} proves
Corollary~\ref{cor:independent}(3).
Finally, $N=3q^2$ with $q$ inert gives infinitely many lengths
with just the stationary direction.\qed

\section*{Declaration of generative AI use}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}